\documentclass[11pt,reqno]{amsart}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,mathtools,amssymb}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}
  \InputIfFileExists{glyphtounicode-cmex.tex}{}{}
\fi
\usepackage[final,expansion=false]{microtype}
\usepackage[letterpaper,margin=1.12in]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Algebraic knots in rational concordance},
  pdfauthor={Fereydoun Memarzanjany},
  pdfsubject={Geometric topology and knot concordance},
  pdfkeywords={algebraic knots, rational concordance, locally flat slice disks, open knot complements, slice-ribbon conjecture, Eichler trace formula},
  pdfcreator={},
  pdfproducer={}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\CP}{\mathbb{CP}}
\newcommand{\CS}{\mathcal{C}_{\mathrm{sm}}}
\newcommand{\CT}{\mathcal{C}_{\mathrm{top}}}
\newcommand{\CQ}{\mathcal{C}_{\Q}}
\newcommand{\cs}{\mathbin{\#}}
\newcommand{\ft}{\widetilde{f}}
\DeclareMathOperator{\Fix}{Fix}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\sgn}{sgn}

\title{Algebraic knots in rational concordance}
\author{Fereydoun Memarzanjany}
\email{F\_Memarzanjany@outlook.com}
\date{January 1, 2027}
\begin{document}

\begin{abstract}
A signed sum of algebraic knots uses links of irreducible plane curve singularities and their reversed mirrors. We show that an unmarked open knot complement detects cancellation of the summands. Suppose the complement is homeomorphic to $\partial X\setminus\partial D$, where $D$ is a properly embedded locally flat disk in a compact connected topological four-manifold $X$. We require $H_2(X;\Q)=0$ and either orientability or $H_3(X;\Q)=0$. Then every nontrivial oriented algebraic type occurs equally often with both signs. Consequently these types are independent in locally flat rational concordance, and every such slice sum bounds a smooth ribbon disk. The obstruction also holds for finite coverings onto the knot complement of degree coprime to an explicit family period, provided the monodromy is solvable, the degree is at most four, or the covering is a finite group quotient.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

A knot can be viewed as the boundary of a surface in a four-ball. The simplest such surface is a disk. Given a collection of knots, which signed sums bound disks? A knot and its reversed mirror always cancel in this sense. We test whether other cancellations are possible for links of plane curve singularities, even when the ambient four-manifold and the identification of the knot are allowed to vary.

A complex plane branch through the origin in $\C^2$ meets a sufficiently small sphere transversely in a single circle with its complex boundary orientation \cite[\S4]{Rudolph1983}. In 1976 Rudolph asked about independence of these knot-cobordism classes \cite[p.~410]{Rudolph1976}. His later account \cite[\S4]{Rudolph1983} singles out a relation expressing one class as a positive sum. The general independence question appears in \cite[Conjecture~1]{CKP2023} and in Problem~1.39(a),(b) of \cite{K3}, for smooth concordance $\CS$ and locally flat topological concordance $\CT$, respectively.

Litherland \cite[Theorems~1 and~3]{Litherland1979} established independence for positive torus knots and ruled out expressing one algebraic knot class as a sum of two or more nontrivial algebraic classes. But Livingston and Melvin \cite[pp.~179--180]{LM1983} found nontrivial algebraically slice combinations. Their averaged Levine--Tristram signatures vanish. Hedden, Kirk and Livingston \cite[Theorems~1 and~2]{HKL2012} found a free abelian subgroup of infinite rank in the algebraic kernel on these generators and a specific four-term example of infinite order. Conway, Kim and Politarczyk \cite[Theorem~1.1 and Corollary~1.2]{CKP2023} proved topological independence at arbitrary depth for a fixed prime power winding at every stage, with positive cabling coefficients coprime to this winding and final coefficient prime and coprime to every earlier one.

The ribbon obstruction is older. Miyazaki's result on iterated torus knots \cite[Corollary~8.4]{Miyazaki1994}, as applied in \cite[p.~765]{CKP2023}, already rules out ribbon disks for nontrivial reduced signed sums of algebraic knots. Hom and Park \cite[Theorem~1.1 and discussion preceding Corollary~1.2]{HP2026} characterize ribbon sums of $\gamma_0$-sharp fibered knots, a class that includes iterated cables of tight fibered knots. The question here is whether allowing locally flat disks in more general fillings permits additional sums.

Rational concordance admits many more relations among general knots. In Cha's notation the kernel of $C_1^{\Z}\to\widehat C_1$ contains a direct sum of infinitely many groups of order two \cite[Theorem~1.4(1), $n=1$, in the preprint]{Cha2007}. One difficulty is visible on first homology. In a rational homology four-ball a disk meridian need only be a nonzero multiple of a generator of the free part of the exterior's first integral homology. Its absolute multiplicity $c$ is the complexity of the disk \cite[\S1.1]{Cha2007}. Example~\ref{ex:even-index} realizes every positive $c$ for each balanced sum. An argument that counts $c$ identical copies modulo two would lose all information for even $c$. Our cyclic operator retains the permutation of the copies. We also allow arbitrary first Betti number of the filling.

On December~22, 2026, Renxun Huang contributed a preprint \cite[Theorem~1.1 and AI disclosure, pp.~1--2]{Huang2026} giving an argument for independence in $\CT$ and hence $\CS$. It uses metabelian twisted Blanchfield pairings, characters from prime-fold branched covers and Fourier analysis of signature jumps. The contributor identifies the text as AI-generated and disclaims personal credit for the results. On December~28, 2026, the author released a Lean formalization of the smooth theorem \cite{Memarzanjany2026}. Both concern the standard ball. We make no claim of priority for that conclusion. Neither argument is an input to the proof below.

We prove cancellation under an unmarked homeomorphism of open complements, then under specified finite coverings. Even the ambient boundary need not be given as a sphere. Our proof uses an invariant Lagrangian in a finite cover of the fiber of a knot complement. A holomorphic trace detects any failure of cancellation. All manifolds are Hausdorff and second countable.

\begin{definition}[Algebraic knots and signed connected sums]\label{def:algebraic-sum}
Equip $\C^2$ with squared radial norm $r^2(z_1,z_2)=|z_1|^2+|z_2|^2$, closed unit four-ball $B^4=\{x\in\C^2:r^2(x)\le 1\}$, and unit three-sphere $S^3=\{x\in\C^2:r^2(x)=1\}$ oriented as $\partial B^4$ by the outward-normal-first convention. A \emph{smooth knot} in $S^3$ is a smooth oriented closed $1$-submanifold diffeomorphic to $S^1$, considered up to orientation-preserving smooth isotopy in $S^3$ (equivalently, ambient isotopy of $S^3$). Let $U=\{(z,0)\in S^3:|z|=1\}$ be the standard unknot oriented counterclockwise. For a smooth knot $K$, its \emph{concordance inverse} $-K$ is the image of $K$ under the orientation-reversing reflection $(z_1,z_2)\mapsto(z_1,\bar{z}_2)$ with curve orientation reversed.

A smooth knot $K\subset S^3$ is \emph{algebraic} if there exist $\varepsilon>0$ and a holomorphic function $f\colon B_\varepsilon(0)\subset\C^2\to\C$ with $f(0)=0$, $df_0=0$, and $df_x\ne 0$ for every $x\in B_\varepsilon(0)\setminus\{0\}$ satisfying $f(x)=0$, such that for each $\rho\in(0,\varepsilon)$ the locus $L_{f,\rho}=\{x\in S^3:f(\rho x)=0\}$ is a single smooth circle that, when oriented by tangent vectors $v$ satisfying $d(r^2)_x(-iv)>0$, is smoothly isotopic to $K$. An algebraic knot $K$ is \emph{nontrivial} if it is not isotopic to $U$. Here $B_\varepsilon(0)$ is open. The positivity condition selects the complex boundary orientation. The smoothness condition off the origin excludes repeated factors, and connectedness of the small link means there is a single branch \cite[\S4]{Rudolph1983}. Where expressly allowed, we also admit $U$ as a separate trivial summand.

Given nontrivial algebraic knots $K_1,\dots,K_n$ ($n\ge 0$) of pairwise distinct oriented isotopy types, indices $i_1,\dots,i_m\in\{1,\dots,n\}$ ($m\ge 0$), and signs $\varepsilon_1,\dots,\varepsilon_m\in\{+1,-1\}$, write
\begin{equation}\label{eq:signed-sum}
  K = \operatorname*{\#}_{j=1}^{m} \varepsilon_j K_{i_j},
  \qquad
  a_i = \sum_{\{j\,:\,i_j=i\}} \varepsilon_j \in \Z
  \quad (1\le i\le n),
\end{equation}
where $\varepsilon_j K_{i_j}$ denotes $K_{i_j}$ if $\varepsilon_j=+1$ and $-K_{i_j}$ if $\varepsilon_j=-1$, and the empty connected sum ($m=0$) denotes a knot isotopic to $U$. We call $a_i$ the \emph{net signed multiplicity} of $K_i$.
\end{definition}

\begin{definition}[Locally flat disks, admissible four-manifolds, and ribbon disks]\label{def:admissible-filling}
Let $X$ be a topological four-manifold with boundary $\partial X$, locally modeled on open subsets of the closed half-space $\R^4_{\ge 0}=\{(x_0,x_1,x_2,x_3)\in\R^4:x_0\ge 0\}$. A subset $D\subset X$ is a \emph{properly embedded locally flat disk} with boundary $J\subset\partial X$ if $D$ is homeomorphic to the closed unit two-disk $D^2$ by a homeomorphism sending $\partial D^2$ onto $J=D\cap\partial X$, and for every $p\in D$ there is an open chart $e\colon V\to\R^4_{\ge 0}$ with $p\in V$ such that $D\cap V=\{x\in V:e_2(x)=e_3(x)=0\}$.

We call a topological four-manifold $X$ \emph{admissible} if $X$ is compact and connected, has boundary $\partial X$, and satisfies
\begin{equation}\label{eq:admissible}
  H_2(X;\Q)=0
  \qquad\text{and}\qquad
  \bigl(X \text{ is orientable} \;\lor\; H_3(X;\Q)=0\bigr).
\end{equation}
No condition is imposed on $H_1(X;\Q)$, $\pi_1(X)$ or the boundary type. A rational homology four-ball will mean a compact connected topological four-manifold with $H_k(X;\Q)=0$ for $k>0$, hence admissible. A smooth proper disk below is embedded and transverse to the boundary, with interior in the interior.

A smooth knot $K\subset S^3$ bounds a \emph{smooth ribbon disk} in $B^4$ if there is a smooth proper embedding $d\colon D^2\hookrightarrow B^4$ transverse to $S^3=\partial B^4$ with $d(\partial D^2)=K$ such that $r^2\circ d$ restricts on $\operatorname{int}(D^2)$ to a Morse function having no interior local maxima (only critical points of Morse index $0$ or $1$).
\end{definition}

Our primary vanishing theorem requires only a homeomorphism between open complements.

\begin{theorem}[Unmarked open-complement vanishing]\label{thm:open-vanishing}
Let $K_1,\dots,K_n$ be pairwise nonisotopic nontrivial algebraic knots, and let $K=\operatorname*{\#}_{j=1}^{m}\varepsilon_j K_{i_j}$ be any signed connected sum with net signed multiplicities $a_1,\dots,a_n\in\Z$ as in~\eqref{eq:signed-sum}. Suppose $X$ is an admissible topological four-manifold containing a properly embedded locally flat disk $D\subset X$ with boundary $J=D\cap\partial X$. If there exists a homeomorphism of open spaces
\begin{equation}\label{eq:open-homeo}
  \Phi\colon \partial X \setminus J \xrightarrow{\;\cong\;} S^3 \setminus K,
\end{equation}
with no prescribed peripheral marking or orientation, then $a_i=0$ for every $i\in\{1,\dots,n\}$.
\end{theorem}

Combining Theorem~\ref{thm:open-vanishing} with an explicit ribbon construction for inverse pairs yields an unconditional equivalence across smooth, locally flat, rational-ball, and open-complement realizations.

\begin{theorem}[Classification and ribbon realization]\label{thm:classification}
Let $L_1,\dots,L_m$ ($m\ge 0$) be algebraic knots or copies of $U$, allowing repetitions, let $\varepsilon_1,\dots,\varepsilon_m\in\{+1,-1\}$, and let $K=\operatorname*{\#}_{j=1}^{m}\varepsilon_j L_j\subset S^3$. The following six conditions are equivalent.
\begin{enumerate}
  \item There exist an admissible topological four-manifold $X$ and a properly embedded locally flat disk $D\subset X$ with boundary $J=D\cap\partial X$ such that $\partial X\setminus J\cong S^3\setminus K$.
  \item There exists a compact connected topological rational homology four-ball $X$ with boundary homeomorphic to $S^3$ in which the image of $K$ bounds a properly embedded locally flat disk.
  \item $K$ bounds a properly embedded locally flat disk in $B^4$.
  \item $K$ bounds a smooth properly embedded two-disk in $B^4$.
  \item $K$ bounds a smooth ribbon disk in $B^4$ whose image is properly locally flat.
  \item For every nontrivial oriented algebraic knot type $K_\alpha$, the net signed count of indices $j\in\{1,\dots,m\}$ with $L_j$ smoothly isotopic to $K_\alpha$ vanishes:
  \[
    \sum_{\{j\,:\,L_j\text{ isotopic to }K_\alpha\}} \varepsilon_j = 0.
  \]
\end{enumerate}
\end{theorem}

\begin{remark}[Scope of the ribbon implication]\label{rem:new-disk}
In Theorem~\ref{thm:classification}, the implication $(6)\Rightarrow(5)$ pairs positive and negative occurrences of each nontrivial type to rewrite $K$ up to smooth isotopy as $J\cs(-J)$ and constructs a \emph{new} smooth ribbon disk in $B^4$. It does not smooth a prescribed locally flat disk $D\subset X$, nor does it address the general four-dimensional Slice--Ribbon conjecture outside signed sums of algebraic knots.
\end{remark}

For knots in $S^3$ use the rational concordance relation of \cite[Definition~2.2 and pp.~11--12 of the preprint]{Cha2007}. Thus an oriented locally flat proper annulus joins $K_0$ to $K_1$ in a compact connected oriented topological cobordism $W$ from $S^3_0$ to $S^3_1$, both end inclusions inducing rational homology isomorphisms. Its incoming boundary has the opposite of the given curve orientation in the incoming copy of $S^3$, and its outgoing boundary has the given orientation. The ambient incoming sphere already occurs with reversed boundary orientation. We denote by $\CQ$ the resulting group for knots in $S^3$, equivalently the image of ordinary concordance in the group allowing rational homology spheres. Connected sum gives natural homomorphisms $\CS\to\CT\to\CQ$.

\begin{corollary}[Independence in smooth, topological, and rational concordance]\label{cor:concordance-groups}
The nontrivial algebraic knots freely generate a free abelian subgroup of $\CQ$. Consequently, the natural homomorphisms $\CS\to\CT\to\CQ$ restrict to isomorphisms on the subgroups generated by algebraic knots, and nontrivial algebraic knots are linearly independent over $\Z$ in $\CS$, $\CT$, and $\CQ$.
\end{corollary}

Theorem~\ref{thm:open-vanishing} is the $w=1$ case of a uniform finite-covering obstruction in which a single integer $N\ge 1$ is fixed from the family prior to choosing signs or multiplicities.

\begin{theorem}[Uniform coprime finite-covering obstruction]\label{thm:covering}
Let $K_1,\dots,K_n$ be algebraic knots or copies of $U$ ($n\ge 0$). There exists an explicit positive integer $N$ depending only on this family with the following property. Let $K=\operatorname*{\#}_{j=1}^{m}\varepsilon_j K_{i_j}$ ($m\ge 0$) be any signed sum from the family. Let $X$ be an admissible topological four-manifold and $D\subset X$ a properly embedded locally flat disk with boundary $J=D\cap\partial X$. Suppose there is a covering map
\begin{equation}\label{eq:open-cover}
  p\colon \partial X \setminus J \longrightarrow S^3 \setminus K
\end{equation}
whose fiber over a basepoint $y_0\in S^3\setminus K$ has finite cardinality $w>0$ satisfying $\gcd(w,N)=1$. Suppose also that at least one of the following holds.
\begin{enumerate}
  \item[\textup{(a)}] the monodromy permutation image of $\pi_1(S^3\setminus K,y_0)$ on $p^{-1}(y_0)$ is a solvable group;
  \item[\textup{(b)}] $w\le 4$; or
  \item[\textup{(c)}] $p$ is a quotient covering map $P\to P/G$ by a finite group $G$ acting on $P=\partial X\setminus J$.
\end{enumerate}
Then for every nontrivial type among $K_1,\dots,K_n$ its net signed multiplicity in $K$ vanishes, and $K$ bounds a smooth ribbon disk in $B^4$.
\end{theorem}

The following examples illustrate the range of the theorem. They show that local flatness, the middle homology condition and a degree restriction cannot simply be dropped. We do not assert that our period is minimal or that every excluded degree or permutation group produces an exception.

\begin{proposition}[Nonvacuity and sharpness of hypotheses]\label{prop:sharpness}
\leavevmode
\begin{enumerate}
  \item \emph{Nonvacuity beyond rational homology balls and odd meridian indices:} Every balanced sum $K=J\cs(-J)$ (including $m=0$, $K=U$) satisfies Theorem~\ref{thm:open-vanishing} in $X=(S^1\times S^3)\setminus\operatorname{int}(B^4)$, where $H_1(X;\Q)\cong H_3(X;\Q)\cong\Q$ and $H_2(X;\Q)=0$, and also bounds smooth proper two-disks in smooth compact oriented rational homology four-balls with boundary $S^3$ realizing every meridian index $c\ge 1$, including all even indices $c$.
  \item \emph{Necessity of local flatness:} In $X=B^4$, the radial cone on the positive trefoil $T_{2,3}$ is a compact properly embedded topological two-disk failing local flatness at a single interior point while having $a_1=1\ne 0$.
  \item \emph{Necessity of $H_2(X;\Q)=0$:} Deleting a small open four-ball around the cusp $[0:0:1]$ of the projective cuspidal cubic $\{y^2z=x^3\}\subset\CP^2$ yields a smooth compact simply connected oriented four-manifold $X$ with $\partial X\cong S^3$, $H_1(X;\Q)=H_3(X;\Q)=0$, and $H_2(X;\Q)\cong\Q$, in which $T_{2,3}$ bounds a smooth properly embedded two-disk ($a_1=1\ne 0$).
  \item \emph{Necessity of $\gcd(w,N)=1$ in Theorem~\ref{thm:covering}:} For $K=T_{2,3}$, there exist a smooth compact connected oriented rational homology four-ball $X$ ($H_k(X;\Q)=0$ for all $k\ge 1$) and a smooth properly embedded two-disk $D\subset X$ such that $\partial X\setminus\partial D$ admits a regular $3$-sheeted cyclic quotient covering onto $S^3\setminus T_{2,3}$ ($w=3\le 4$, cyclic solvable monodromy, $\gcd(3,6)=3\ne 1$), yet $a_1=1\ne 0$.
\end{enumerate}
\end{proposition}

\subsection*{Outline of the proof and organization}
Section~\ref{sec:methodology} describes how the arguments were developed and the scope of existing formal proofs. Section~\ref{sec:fiber} constructs the pages and recovers a cabling sequence from eigenvalue multiplicities modulo two. Section~\ref{sec:open-rigidity} uses the single end to identify an eligible covering and recover the correct filling slope. In Section~\ref{sec:covers} a finite quotient retains all restrictions from a possibly infinite-dimensional first homology group. A second cover gives a real invariant Lagrangian. In Section~\ref{sec:trace} an unbalanced summand selects a central deck transformation. After cutting and capping the lifted page, all fixed points contribute with one strict sign to the imaginary part of the holomorphic trace. The Lagrangian forces this trace to be real. Section~\ref{sec:converse-sharpness} constructs the ribbon disk and gives the examples.

\section{Methodology}\label{sec:methodology}

F.~Memarzanjany directed the project and selected the problems and verification goals. AI tools contributed substantially to the mathematics, formal proofs and writing. OpenAI GPT and Astra agents and Google Gemini models assisted earlier proof searches and Lean development. The earlier work developed the class-two cover strategy and a combinatorial surface trace. The tagged smooth release \cite{Memarzanjany2026} uses Lean~4.34.1 and Mathlib. Its \texttt{NOTICE} records adaptations from \emph{Quantum topology in Lean} by Anthropic PBC and contributors, including David Jordan, Agnes Beaudry and Nima Afkhami-Jeddi \cite{QuantumTopology}.

Google Gemini~4 Carbon prepared the unified analytic draft, including the diagrams, literature discussion and bibliography, and developed the extension of the earlier rational-ball argument to the hypotheses here. OpenAI GPT-6.3 Astra (Max) reviewed the draft, checked references and formal statements, and revised the exposition and proofs, in particular the end and slope argument, cohomology with compact supports, rotation conventions and geometric constructions. These are AI-assisted checks. Human specialist review is outstanding.

The public software \cite{Memarzanjany2026} includes the smooth vanishing and independence theorems in \texttt{Frontier.RudolphProof10}. A private Lean development contains statements and proofs corresponding to the unmarked obstruction, classification and finite-cover conclusions by a different route, using chain duality and a combinatorial trace. It has no public version cited here. A local kernel replay used previously built objects. A separate local Lean~4.37.1 build and comparison checked a revised wrapper for the open-complement conclusion alone. These checks do not establish the rational concordance group argument or certify the four geometric examples as a collection. The public release concerns the smooth case. Neither development certifies the analytic argument below. No numerical computation, software output or private dataset is needed to check the proofs in this paper.

\section{Iterated cable fibrations and spectral parity}\label{sec:fiber}

We measure angles in turns ($\R/\Z$, so one full counterclockwise turn has measure $+1$ and corresponds on $S^1\subset\C$ to $x\mapsto e^{2\pi i x}$). For a smooth knot $L\subset S^3$ with zero-framed tubular neighborhood $S^1_\zeta\times D^2_w$, our orientation convention from Definition~\ref{def:algebraic-sum} orders $(\text{positive longitude }x,\text{increasing normal radius }|w|,\text{positive meridian }\theta)$ positively in $S^3$: this can be seen in the unknot tube $(\sqrt{1-r^2}e^{2\pi i x},r e^{2\pi i\theta})$ at $0<r<1$. At $x=\theta=0$ the outward normal followed by the three coordinate vectors in order $x,r,\theta$ has positive determinant in the complex coordinate orientation. Rotations preserve that sign. Under the concordance inverse $L\mapsto -L$, reflection $(z_1,z_2)\mapsto(z_1,\bar{z}_2)$ reverses ambient orientation while $z\mapsto\bar{z}$ reverses the knot orientation; hence positive meridians are preserved and zero-framed longitudes are negated.

By the Puiseux cabling description \cite[\S4, Lemma~4.1]{Borodzik2012}, \cite[p.~1182]{HKL2012}, each nontrivial algebraic knot $K_\alpha$ admits an iterated zero-framed presentation
\begin{equation}\label{eq:puiseux-tower}
  K_\alpha^{(0)} = U,
  \qquad
  K_\alpha^{(r)} = C_{a_r,b_r}\bigl(K_\alpha^{(r-1)}\bigr)
  \quad (1\le r\le h),
  \qquad
  K_\alpha = K_\alpha^{(h)},
\end{equation}
of depth $h\ge 1$, where at each stage $r\in\{1,\dots,h\}$ the integers $(a_r,b_r)$ are coprime, $a_r$ is the longitudinal winding, $b_r$ is the linking number with $K_\alpha^{(r-1)}$, and
\begin{equation}\label{eq:cable-growth}
  2 \le a_r < b_r \quad (1\le r\le h),
  \qquad
  b_{r+1} > a_{r+1} a_r b_r \quad (1\le r<h).
\end{equation}
Indeed the first Puiseux pair is normalized with the smaller entry first, and the next meridional coefficient is the previous product times the new winding plus a positive Puiseux increment. We need only this direction of the classification. We verify uniqueness of the normalized tuple using Lemma~\ref{lem:spectral-parity} below. Reflection followed by reversal of the cable orientation changes $(a_r,b_r)$ to $(a_r,-b_r)$ relative to the reversed mirror companion. Thus a negative summand negates every $b_r$ in the tower.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  >=Latex,
  font=\footnotesize,
  piece/.style={draw, rounded corners=2pt, thick, minimum height=7mm, inner xsep=4.5pt, fill=white},
  collar/.style={draw, dashed, rounded corners=1.5pt, minimum height=6mm, inner xsep=3.5pt, fill=gray!10}
]
  \node[piece] (cap) {$D_{\mathrm{out}}$};
  \node[piece, right=4.5mm of cap] (join) {$P_{\mathrm{join}}$ (fixed)};
  \draw[thick] (cap) -- (join);

  \node[collar, above right=4.5mm and 6mm of join] (rc1) {root $A_1$: $B_1=\frac{\varepsilon_1}{a_{1,h_1} b_{1,h_1}}$};
  \node[collar, below right=4.5mm and 6mm of join] (rcm) {root $A_m$: $B_m=\frac{\varepsilon_m}{a_{m,h_m} b_{m,h_m}}$};

  \node[piece, right=5mm of rc1] (sh1h) {shell $h$ ($n_h=1$)};
  \node[piece, right=5mm of sh1h] (sh11) {shells ($n_r$) $\to n_0$ disks};

  \node[piece, right=5mm of rcm] (shmh) {shell $h$ ($n_h=1$)};
  \node[piece, right=5mm of shmh] (shm1) {shells ($n_r$) $\to n_0$ disks};

  \draw[thick] (join.east) -- (rc1.west);
  \draw[thick] (join.east) -- (rcm.west);
  \draw[thick] (rc1) -- (sh1h);
  \draw[thick] (sh1h) -- (sh11);
  \draw[thick] (rcm) -- (shmh);
  \draw[thick] (shmh) -- (shm1);

  \node at ($(rc1.south)!0.5!(rcm.north)$) {$\vdots$};
\end{tikzpicture}
\caption{Tree decomposition of the closed page $F$ of a signed connected sum $K=\operatorname*{\#}_{j=1}^m\varepsilon_j K_{i_j}$. The shell labels suppress the summand index. Every collar seam separates $F$; non-root collars cycle in orbits of size $n_r\ge 2$, while each root collar $A_j$ joins the stationary planar connector $P_{\mathrm{join}}$ to the outermost shell ($n_h=1$) of summand $j$.}\label{fig:open-book}
\end{figure}

\begin{lemma}[Iterated cable open book and separating tree structure]\label{lem:open-book}
Let $K=\operatorname*{\#}_{j=1}^{m}\varepsilon_j K_{i_j}$ ($m\ge 1$) be a nonempty signed connected sum of nontrivial algebraic knots, where summand $j$ has cabling tuple $((a_{j,1},b_{j,1}),\dots,(a_{j,h_j},b_{j,h_j}))$ satisfying~\eqref{eq:cable-growth}, and define $n_{j,h_j}=1$ and $n_{j,r-1}=a_{j,r}n_{j,r}$ for $1\le r\le h_j$. Put
\begin{equation}\label{eq:period-S}
  S = \lcm\bigl\{\, n_{j,r-1} b_{j,r} : 1\le j\le m,\; 1\le r\le h_j \,\bigr\} \ge 6.
\end{equation}
Then the compact knot exterior $E_K=S^3\setminus\operatorname{int}\nu(K)$ carries a smooth fibration over $S^1=\R/\Z$ with compact connected oriented Seifert surface fiber $F_0$ ($\partial F_0=\lambda_K$, the zero-framed longitude of $K$), unit-speed phase flow $\phi_t$, and time-$1$ return $f_0\colon F_0\to F_0$ equal to the identity near $\partial F_0$, such that capping $\partial F_0$ by a disk $D_{\mathrm{out}}$ yields a closed oriented surface $F=F_0\cup_{\partial F_0}D_{\mathrm{out}}$ and smooth orientation-preserving diffeomorphism $f\colon F\to F$ with the following properties.
\begin{enumerate}
  \item Orienting $F$ by putting positive meridian phase first, $F$ is a union of compact surfaces joined along disjoint separating product collars (Figure~\ref{fig:open-book}). For each $j\in\{1,\dots,m\}$, a \emph{root collar} $A_j\cong(\R/\Z)_x\times[0,1]_s$ connects the fixed planar joining surface $P_{\mathrm{join}}$ ($s=0$) to the outermost shell of summand $j$ ($s=1$), in positively oriented page coordinates $(x,s)$ on which
  \begin{equation}\label{eq:root-shear}
    f(x,s) = \bigl(x + B_j\rho(s),\, s\bigr),
    \qquad
    B_j = \frac{\varepsilon_j}{a_{j,h_j} b_{j,h_j}},
    \qquad
    0 < |B_j| \le \frac{1}{6},
  \end{equation}
  for a smooth function $\rho\colon[0,1]\to[0,1]$ equal to $0$ near $0$ and $1$ near $1$.
  \item Outside the open collars, $f^S=\mathrm{id}$. Every non-root collar belongs to a cyclic $f$-orbit of size $n_{j,r}\ge 2$ ($0\le r\le h_j-1$), where $n_{j,r}\mid S$.
  \item Capping all pieces after removing the open collars decomposes cohomology orthogonally with respect to the cup pairing as $H^1(F;\Z)\cong\bigoplus_{j=1}^{m}V_{j,\Z}$, where each $V_{j,\Z}$ is $f^*$-invariant, $(f^*)^S=\mathrm{id}$ on $H^1(F;\Z)$, and $\det(I-f_*\mid H_1(F;\Z))=\pm 1$.
\end{enumerate}
\end{lemma}

\begin{proof}
Fix a summand $j$ and suppress the index $j$, writing $(a_r,b_r)_{r=1}^h$, $\varepsilon=\varepsilon_j$, and $n_h=1$, $n_{r-1}=a_r n_r$. Fix a smooth cutoff $\chi\colon[0,4]\to[0,1]$ equal to $1$ on $[0,2]$ and $0$ on $[3,4]$. In a zero-framed companion tube $S^1_\zeta\times\{|w|\le 4\}$, define $d=w^{a}-\chi(|w|)\zeta^{\varepsilon b}$ for a stage $(a,b)$. For $|w|\le 2$ we have $\chi(|w|)=1$, so $d=0$ is $w^a=\zeta^{\varepsilon b}$ on $|w|=1$, parametrized injectively (since $\gcd(a,b)=1$) by $(\zeta,w)=(z^a,z^{\varepsilon b})$ ($|z|=1$). For $2<|w|\le 4$ we have $|w|^a>2^a\ge 4>1\ge\chi(|w|)|\zeta^{\varepsilon b}|$, so $d\ne 0$. On $\{|d|\le\delta\}$ for small $\delta\in(0,1/2)$, setting $\zeta=z^a$ and taking the principal $a$-th root branch $w=z^{\varepsilon b}(1+d z^{-\varepsilon a b})^{1/a}$ gives smooth zero-framed tube coordinates $(z,d)\in S^1\times\{|d|\le\delta\}$ around the cable; indeed, replacing $z$ by $e^{2\pi i k/a}z$ visits all $a$ branches of $\zeta^{\varepsilon b/a}$ by $\gcd(a,b)=1$, and a pushoff at constant nonzero $d$ has constant phase. The map $d/|d|$ on the shell agrees at $|w|=4$ with $(w/|w|)^a$ and thus extends over the companion exterior by the $a$th power of its meridian phase map. Since the degree on a cable meridian is $+1$, the extension computes linking number with the cable. Thus the pushoff has linking number zero. Here $z$ increases in the oriented cable direction and $d$ is positive in the complex normal coordinate, since $\partial d/\partial w=aw^{a-1}$ is nonzero near the cable.

Rescale each consecutive normal disk by a positive constant, inserting radial collars for gluing. On shell $r$ ($X_r=\{|w_r|\le 4,\,|d_r|\ge\delta_r\}$), define global phase to be $\frac{1}{2\pi}n_r\arg d_r\in\R/\Z$, starting on the innermost unknot exterior $D^2\times S^1_v$ with phase $\frac{1}{2\pi}n_0\arg v$ and rotating $v$ at speed $1/n_0$. On shell $r$, advancing global phase by $t$ turns rotates $(\zeta_r,w_r)$ through $(\varepsilon t/(n_r b_r),\, t/(n_r a_r))$ turns, which multiplies $d_r$ by $e^{2\pi i t/n_r}$ (advancing $n_r\arg d_r$ by $t$ turns) and rotates $(z_r,d_r)$ through $(\varepsilon t/(n_{r-1}b_r),\, t/n_r)$ turns. Because the normal rotation speed $t/n_r=t/(n_{r+1}a_{r+1})$ matches the normal speed of stage $r+1$, smooth radial interpolation of the longitudinal speed across an intervening product collar $S^1\times[0,1]\times S^1_{\mathrm{mer}}$ (constant near both ends) glues all stages of summand $j$ into a smooth fibration of $E_{\varepsilon_j K_{i_j}}$ over $S^1$. This also applies to the overlap with the unknot exterior, whose disk coordinate is held fixed.

To form $E_K$, let $P_{\mathrm{join}}\subset\C$ be a closed disk $\{|\xi|\le R_0\}$ with $m$ open disks $D_j=\{|\xi-c_j|<r_0\}$ removed. Choose their closures disjoint and in the interior. Equip $P_{\mathrm{join}}\times S^1_\theta$ with phase $\theta$ rotating at unit speed while $P_{\mathrm{join}}$ stays fixed, and glue $\partial E_{\varepsilon_j K_{i_j}}$ to $\partial D_j\times S^1_\theta$ by matching phase $\theta$ to the positive meridian phase of $\varepsilon_j K_{i_j}$ and the counterclockwise angle $\alpha_j$ around $c_j$ to the positive longitude $x_j$ of $\varepsilon_j K_{i_j}$. Filling the outer boundary $\partial_0 P_{\mathrm{join}}\times S^1_\theta$ with a meridian solid torus $\partial_0 P_{\mathrm{join}}\times D^2_{\mathrm{mer}}$ ($\partial D^2_{\mathrm{mer}}=S^1_\theta$) caps the annuli $\gamma\times S^1_\theta$ for a system of disjoint arcs $\gamma$ between points of $\partial_0 P_{\mathrm{join}}$ separating the holes into individual annuli. The resulting spheres meet the filling core twice each. Cutting on them and filling the sphere ends with trivial ball--arc pairs leaves the single-hole constructions, each precisely a meridional filling of a summand exterior with its oriented core. This realizes $E_K$ as the exterior of $K=\operatorname*{\#}_{j=1}^m\varepsilon_j K_{i_j}$, with $\partial_0 P_{\mathrm{join}}=\partial F_0=\lambda_K$. Near hole $j$, let $s\in[0,1]$ increase linearly as $|\xi-c_j|$ decreases from $P_{\mathrm{join}}$ ($s=0$) into shell $h_j$ ($s=1$); in $\C$, $(\partial_{x_j},\partial_s)=(\partial_{\alpha_j},-c_0\partial_{|\xi-c_j|})$ ($c_0>0$) shares the positive orientation of $(\partial_{|\xi-c_j|},\partial_{\alpha_j})$, matching $(x_j,\text{increasing radius},\text{phase})\sim(\text{phase},x_j,\text{increasing radius})$ in $E_{\varepsilon_j K_{i_j}}$. Interpolating longitudinal speed from $0$ at $s=0$ to $\varepsilon_j/(n_{j,h_j-1}b_{j,h_j})=\varepsilon_j/(a_{j,h_j}b_{j,h_j})=B_j$ at $s=1$ gives~\eqref{eq:root-shear}, with $|B_j|\le 1/(2\cdot 3)=1/6$ by~\eqref{eq:cable-growth}.

On each shell $X_r$, the unscaled map $\frac{1}{2\pi}\arg d_r\colon X_r\to S^1$ is a fibration mapping a cable meridian onto $\pi_1(S^1)=\Z$, so its fiber is connected; scaling by $n_r$ gives $n_r$ disjoint connected pieces permuted cyclically by $f$, each having one inner rim and $a_r$ outer rims attached to distinct companion sheets. Thus the pieces and collars of $F=F_0\cup D_{\mathrm{out}}$ form a tree rooted at the punctured sphere $P_{\mathrm{join}}\cup D_{\mathrm{out}}$. Every collar is separating, so Mayer--Vietoris identifies $H^1(F;\Z)$ isometrically with the orthogonal sum of $H^1$ of the capped pieces (the connector with all holes capped and the innermost capped disks contributing $0$), grouped by summand as $\bigoplus_{j=1}^m V_{j,\Z}$. Outside open collars, every denominator $n_{j,r-1}b_{j,r}$ and $n_{j,0}\mid n_{j,0}b_{j,1}$ divides $S$, so $f^S=\mathrm{id}$ off open collars; on separating collars $f^S$ is a power of a separating Dehn twist, which acts trivially on $H^1(F;\Z)$. Finally, capping the single boundary circle $\partial F_0$ induces $H_1(F_0;\Z)\xrightarrow{\cong}H_1(F;\Z)$, and the Wang sequence of $E_K\to S^1$ gives $\operatorname{coker}(I-f_*\mid H_1(F;\Z))=0$, so $\det(I-f_*\mid H_1(F;\Z))=\pm 1$. We use $F_{j,0}$ for the one-boundary summand page on the shell side of the joining rim of $A_j$, including that collar. The identification of $V_{j,\Z}$ with its first cohomology intertwines the return maps.
\end{proof}

\begin{lemma}[Mod-$2$ spectral parity at arbitrary index and coprime power]\label{lem:spectral-parity}
In the setting of Lemma~\ref{lem:open-book}, fix integers $c\ge 1$ and $w\ge 1$ with $\gcd(w,S)=1$, and let $p$ be a prime not dividing $cS$. Put $k=\F_p$ and $V_j=V_{j,\Z}\otimes_\Z k$. On $V_j^{\oplus c}$, define the $c$-block cyclic operator $D_{j,w}\colon V_j^{\oplus c}\to V_j^{\oplus c}$ sending $(v_0,\dots,v_{c-1})\mapsto(f_w^* v_{c-1},v_0,\dots,v_{c-2})$, where $f_w=f^w$. Then over $\bar{k}$, the function assigning to each $\lambda\in\bar{k}^\times$ the multiplicity modulo $2$ of $\lambda$ as an eigenvalue of $D_{j,w}$ on $V_j^{\oplus c}$ is nonzero and uniquely determines the cabling tuple $((a_{j,1},b_{j,1}),\dots,(a_{j,h_j},b_{j,h_j}))$, hence the unsigned algebraic knot type $K_{i_j}$.
\end{lemma}

\begin{proof}
Suppress $j$ and write $(a_r,b_r)_{r=1}^h$, $n_h=1$, $n_{r-1}=a_r n_r$. For $w=c=1$, the infinite cyclic cover of $E_{\varepsilon K_i}$ deformation retracts onto $F_{j,0}$, so $tI-f_*$ on $H_1(F_{j,0};\Q)$ presents the rational Alexander module for one choice of deck generator. Inverting the generator leaves the Alexander polynomial unchanged up to units. The cohomology action is the transpose of the homology action. By the satellite Alexander polynomial formula \cite[p.~1183]{HKL2012} (and reciprocity $\Delta_{-L}(t)\doteq\Delta_L(t)$), the characteristic polynomial of $f^*$ on $V_{j,\Z}$ equals, up to a monomial unit $\pm t^\nu$,
\begin{equation}\label{eq:alex-prod}
  \Delta(t) \doteq \frac{t-1}{t^{n_0}-1} \prod_{r=1}^{h} \frac{t^{n_{r-1}b_r}-1}{t^{n_r b_r}-1}.
\end{equation}
On $V_j$, every eigenvalue $\zeta$ of $f^*$ over $\bar{k}$ satisfies $\zeta^S=1$ by Lemma~\ref{lem:open-book}(3). Since $\gcd(w,S)=1$, the map $\zeta\mapsto\zeta^w$ permutes the group $\mu_S(\bar{k})$ of $S$-th roots of unity and maps the subgroup $\mu_d(\bar{k})$ of order $d$ bijectively onto itself for every $d\mid S$; by~\eqref{eq:alex-prod} the multiplicities are sums and differences of the corresponding subgroup indicators. Thus $(f^*)^w$ has the exact same eigenvalue multiplicity function on $\mu_S(\bar{k})$ as $f^*$, so its characteristic polynomial is still $\Delta(t)$ up to units. By block elimination on the $c$-cycle $D_{j,w}$, the characteristic polynomial of $D_{j,w}$ on $V_j^{\oplus c}$ equals $\det(t^c I - (f^*)^w)\doteq\Delta(t^c)$.

Because $p\nmid cS$, the polynomial $t^{cS}-1$ is separable over $k$. For each divisor $d\mid S$, the factor $t^{cd}-1$ has $cd$ simple roots in $\bar{k}^\times$, forming the subgroup $\mu_{cd}(\bar{k})$ of order $cd$. Taking root multiplicities of $\Delta(t^c)$ modulo $2$ therefore yields the $\F_2$-linear combination of subgroup indicator functions
\begin{equation}\label{eq:parity-ind}
  \varpi(\lambda) = \mathbf{1}_{\mu_c}(\lambda) + \mathbf{1}_{\mu_{c n_0}}(\lambda)
  + \sum_{r=1}^{h}\Bigl(\mathbf{1}_{\mu_{c n_{r-1}b_r}}(\lambda) + \mathbf{1}_{\mu_{c n_r b_r}}(\lambda)\Bigr)
  \in \F_2 \qquad (\lambda\in\bar{k}^\times).
\end{equation}
By~\eqref{eq:cable-growth}, we have $1<n_0=a_1 n_1<b_1 n_1$ (since $a_1<b_1$), $n_r b_r < a_r n_r b_r = n_{r-1}b_r$, and for $1\le r<h$, $n_{r-1}b_r = a_{r}a_{r+1}n_{r+1}b_r < n_{r+1}b_{r+1}$ because $b_{r+1}>a_{r+1}a_r b_r$. Hence the $2h+2$ orders
\[
  c < c n_0 < c n_1 b_1 < c n_0 b_1 < c n_2 b_2 < c n_1 b_2 < \dots < c n_h b_h < c n_{h-1} b_h
\]
increase strictly. Indicator functions of distinct subgroups $\mu_{d_1},\dots,\mu_{d_q}\subset\mu_{cS}(\bar{k})$ are linearly independent over $\F_2$: evaluating a nontrivial relation at a generator of $\mu_{d_{\max}}$ (which exists in $\bar{k}^\times$ because $p\nmid cS$) yields $1=0$ in $\F_2$. Consequently, the set of orders $d$ occurring in~\eqref{eq:parity-ind} is uniquely determined by $\varpi$, is nonempty ($h\ge 1$), and satisfies $\varpi\ne 0$. Sorting these $2h+2$ strictly increasing orders recovers $c$ as the smallest entry, $h$ from the count $2h+2$, each $a_r=(c n_{r-1}b_r)/(c n_r b_r)$ from successive upper pairs, then $n_h=1$, $n_{r-1}=a_r n_r$, and finally $b_r=(c n_r b_r)/(c n_r)$ for every $1\le r\le h$.

In particular two presentations of the same oriented knot have the same normalized tuple. For $c=w=1$ choose a prime avoiding both periods and compare their Alexander polynomials. The argument also distinguishes different tuples when comparing two summands of one word.
\end{proof}

\section{Open complements, orientation recovery, and monodromy rigidity}\label{sec:open-rigidity}

We now pass from an unmarked covering $p\colon\partial X\setminus J\to S^3\setminus K$ (including a homeomorphism when $w=1$) to a compact oriented four-manifold exterior $X_D$ whose boundary is the closed-page mapping torus of $(F,f^w)$.

\begin{lemma}[Boundary connectedness, single end, and ambient orientability]\label{lem:orientation}
Let $X$ be an admissible topological four-manifold containing a properly embedded locally flat disk $D\subset X$ with boundary $J=D\cap\partial X$, let $K\subset S^3$ be a smooth knot, and let $p\colon P=\partial X\setminus J\to S^3\setminus K$ be a covering map whose fibers have finite cardinality $w>0$. Then the following assertions hold.
\begin{enumerate}
  \item $\partial X$ is a closed, connected, orientable topological three-manifold;
  \item $D$ admits a closed linear $D^2$-bundle neighborhood $\nu(D)\cong D\times D^2$ in $X$ meeting $\partial X$ in a closed tubular neighborhood $\nu_{\partial X}(J)\cong J\times D^2$, so that $E_J=\partial X\setminus\operatorname{int}_{\partial X}\nu_{\partial X}(J)$ is a compact connected orientable three-manifold with torus boundary $\partial E_J\cong T^2$ and interior $\operatorname{int}(E_J)\cong P$; in particular, $P$ is path-connected and has one end; and
  \item $X$ is orientable.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $X$ is a compact topological four-manifold with boundary, $\partial X$ is a closed topological three-manifold, nonempty because $\varnothing\ne\partial D^2\cong J\subset\partial X$. Pull back the orientation of $S^3\setminus K$ along the local homeomorphism $p$ to orient the open three-manifold $P=\partial X\setminus J$. At every point $q\in J$, restricting a locally flat half-space chart of $(X,D)$ (Definition~\ref{def:admissible-filling}) to $\partial X=\{x_0=0\}$ yields an open chart $e_q\colon V_q\xrightarrow{\cong}B^3\subset\R^3$ with $V_q\cap J\cong B^1\times\{0\}^2$. Because $V_q\setminus J\cong B^1\times(B^2\setminus\{0\})$ is connected and nonempty, the transition between $e_q|_{V_q\setminus J}$ and the oriented atlas of $P$ has constant local degree $+1$ or $-1$ on $V_q\setminus J$; postcomposing $e_q$ by $(x_1,x_2,x_3)\mapsto(x_1,x_2,-x_3)$ if needed makes this local degree $+1$. On any overlap $V_q\cap V_{q'}$, local degree of $e_{q'}\circ e_q^{-1}$ is locally constant and equals $+1$ on the dense open subset $(V_q\cap V_{q'})\setminus J$, hence equals $+1$ everywhere on $V_q\cap V_{q'}$. Thus $\partial X$ is orientable.

If $\partial X$ had a connected component $Y_0$ disjoint from $J$, then $Y_0\subset P$ would be a compact connected component of $P$, so $p(Y_0)$ would be compact and both open and closed in the connected noncompact space $S^3\setminus K$, which is impossible. Thus every component of $\partial X$ meets the connected circle $J$, proving that $\partial X$ is connected and completing~(1).

By the topological tubular neighborhood theorem for compact proper locally flat submanifolds in four-manifolds \cite[Definition~5.3 and Theorem~5.5]{FNOP2025}, $D\subset X$ admits a closed linear $D^2$-bundle neighborhood $\nu(D)$ meeting $\partial X$ in a closed $D^2$-bundle neighborhood $\nu_{\partial X}(J)$ of $J$. Since $D\cong D^2$ is contractible, $\nu(D)\cong D\times D^2$ and $\nu_{\partial X}(J)\cong J\times D^2$, with boundary $\partial E_J\cong J\times S^1\cong T^2$ connected. Because $\partial X$ is connected and $J$ has codimension $2$ in flat charts, $P=\partial X\setminus J$ is path-connected and has the single end collared by $\partial E_J\times[0,1)$, proving~(2). In fact the punctured tube adds a product end to $E_J$. Compressing that end into an interior collar identifies $P$ with $\operatorname{int}(E_J)$. In the finite covering, the preimage of a sufficiently far peripheral collar is connected. Each of its components is a connected finite covering of a torus times a half-open interval and contributes a separate end, since the preimage of the complementary compact core is compact.

For~(3), if $X$ is assumed orientable there is nothing to show. Assume instead $H_3(X;\Q)=0$. By~(1), $\partial X$ is a closed connected orientable three-manifold, so $H_3(\partial X;\Q)\cong\Q$. The exact sequence $H_4(X,\partial X;\Q)\xrightarrow{\partial}H_3(\partial X;\Q)\to H_3(X;\Q)=0$ forces $H_4(X,\partial X;\Q)\ne 0$. If $X$ were nonorientable, its connected orientable double cover $\pi\colon(\widetilde{X},\partial\widetilde{X})\to(X,\partial X)$ (compare \cite[\S3.3, Theorems~3.26 and~3.43]{Hatcher2002}) would carry an orientation-reversing deck involution $\tau$ acting by $-1$ on the one-dimensional space $H_4(\widetilde{X},\partial\widetilde{X};\Q)\cong\Q$, while rational transfer $\frac{1}{2}\operatorname{tr}$ embeds $H_4(X,\partial X;\Q)$ into $H_4(\widetilde{X},\partial\widetilde{X};\Q)^{\tau_*=+1}=0$, a contradiction. Hence $X$ is orientable.
\end{proof}

\begin{lemma}[Monodromy rigidity for coprime one-ended coverings]\label{lem:monodromy-rigidity}
Let $K=\operatorname*{\#}_{j=1}^{m}\varepsilon_j K_{i_j}$ ($m\ge 1$) have period $S$ as in~\eqref{eq:period-S}, and let $p\colon P\to S^3\setminus K$ be a $w$-sheeted covering map ($w>0$) from a path-connected space $P$ having one end (in the sense that for a peripheral torus collar $\partial E_K\times(0,1]\subset S^3\setminus K$, the preimage $p^{-1}(\partial E_K\times(0,1])$ is path-connected). Suppose $\gcd(w,S)=1$, and let $\rho\colon\Pi_K=\pi_1(S^3\setminus K,y_0)\to\operatorname{Sym}(p^{-1}(y_0))$ be the monodromy permutation action at a basepoint $y_0\in\partial E_K\times(0,1]$. The following hold.
\begin{enumerate}
  \item $\rho(\mu_K)^w=1$, and the subgroup $H=\rho(\pi_1(F_0))\trianglelefteq\im(\rho)$ is perfect ($[H,H]=H$).
  \item If $\im(\rho)$ is solvable, or $w\le 4$, or $p$ is a quotient covering $P\to P/G$ by a finite group $G$, then $H=\{1\}$ and $p$ is isomorphic over $S^3\setminus K$ to the unique connected $w$-fold cyclic covering $(S^3\setminus K)_w\to S^3\setminus K$.
\end{enumerate}
\end{lemma}

\begin{proof}
Because $p^{-1}(\partial E_K\times(0,1])$ is path-connected, the peripheral subgroup $B=\rho(\pi_1(\partial E_K\times(0,1]))=\langle\rho(\mu_K),\rho(\lambda_K)\rangle\le\operatorname{Sym}(p^{-1}(y_0))$ acts transitively on the $w$-element fiber $p^{-1}(y_0)$. Since $\pi_1(\partial E_K)\cong\Z^2$ is abelian, $B$ is a transitive abelian permutation group on $w$ points; any element of an abelian group fixing one point of a transitive orbit fixes the entire orbit, so $B$ acts freely and transitively, giving $|B|=w$ and hence $\rho(\mu_K)^w=1$ by Lagrange's theorem.

Since $\Pi_K=\pi_1(F_0)\rtimes\langle\mu_K\rangle$, $H=\rho(\pi_1(F_0))$ is normal in $\im(\rho)$, and conjugation by $\rho(\mu_K)$ induces an automorphism $\alpha\in\operatorname{Aut}(H)$ satisfying $\alpha^w=\mathrm{id}_H$ because $\rho(\mu_K)^w=1$. Suppose toward a contradiction that $H_{\mathrm{ab}}=H/[H,H]$ is nontrivial. Choose a prime $q\mid|H_{\mathrm{ab}}|$ and let $\mathbb{K}=\overline{\F}_q$. Then $W=\Hom(H,\mathbb{K}^+)=\Hom(H_{\mathrm{ab}},\mathbb{K}^+)\ne 0$ is a nonzero finite-dimensional $\mathbb{K}$-vector space on which the pullback operator $T_\alpha(\chi)=\chi\circ\alpha$ satisfies $T_\alpha^w=\mathrm{id}_W$. Because $\mathbb{K}$ is algebraically closed, $T_\alpha$ admits an eigenvector $\chi\in W\setminus\{0\}$ with eigenvalue $u\in\mathbb{K}^\times$ satisfying $u^w=1$. Pulling $\chi$ back along $\pi_1(F_0)\twoheadrightarrow H$ gives a nonzero class $\tilde{\chi}\in\Hom(\pi_1(F_0),\mathbb{K}^+)=H^1(F_0;\mathbb{K})\cong H^1(F;\mathbb{K})$ that is an eigenvector of $f^*$ (or $(f^*)^{-1}$, according to orientation of $\mu_K$) with eigenvalue $u\in\mathbb{K}^\times$. By Lemma~\ref{lem:open-book}(3), $(f^*)^S=\mathrm{id}$ on $H^1(F;\Z)$ and hence on $H^1(F;\mathbb{K})$, forcing $u^S=1$. Since $\gcd(w,S)=1$, $u^w=u^S=1$ implies $u=1$. However, $\det(I-f_*\mid H_1(F;\Z))=\pm 1$ by Lemma~\ref{lem:open-book}(3), so $I-f^*$ is invertible over $\mathbb{K}$ in every characteristic $q$, contradicting $\tilde{\chi}\ne 0$. Thus $H_{\mathrm{ab}}=\{1\}$, proving~(1).

For~(2), if $w\le 4$ then $\operatorname{Sym}(p^{-1}(y_0))\cong S_w$ is solvable, so $\im(\rho)$ is solvable. If $p$ is a quotient covering $P\to P/G$ by a finite group $G$, let $G_{\mathrm{eff}}$ be the quotient of $G$ by its kernel of action on $P$; since $P$ is path-connected, $P\to S^3\setminus K$ is a regular $G_{\mathrm{eff}}$-cover with $|G_{\mathrm{eff}}|=w$, so $\im(\rho)\cong G_{\mathrm{eff}}$ and the transitive peripheral subgroup $B\le\im(\rho)$ of order $|B|=w$ equals $\im(\rho)$, making $\im(\rho)$ abelian and hence solvable. In all three cases $\im(\rho)$ is solvable, so its subgroup $H$ is both solvable and perfect, forcing $H=\{1\}$. Thus $\rho$ factors through $\Pi_K/\pi_1(F_0)\cong\Z\langle\mu_K\rangle$ with transitive cyclic image of order $w$, identifying $p$ with $(S^3\setminus K)_w\to S^3\setminus K$.
\end{proof}

\begin{proposition}[Compact disk exterior and closed-page boundary]\label{prop:closed-exterior}
Assume the covering and filling hypotheses of Theorem~\ref{thm:covering} for a nonempty word of nontrivial summands, with $\gcd(w,S)=1$ for its period~\eqref{eq:period-S}. Let $\nu(D)\cong D\times D^2$ be as in Lemma~\ref{lem:orientation}(2) and set $X_D=X\setminus\operatorname{int}_X\nu(D)$, straightening corners \cite[Remark~5.7 and Lemma~5.8]{FNOP2025}.
\begin{enumerate}
  \item $X_D$ is a compact, connected, orientable topological four-manifold with boundary $\partial X_D=E_J\cup_{\partial D\times S^1}(D\times S^1)$, having finite CW homotopy type and satisfying $H_2(X_D;\Q)=0$ and $H_2(X_D,E_J;\Q)=0$.
  \item After orienting $X$ suitably, $\partial X_D$ is orientation-preservingly homeomorphic to the closed-page mapping torus $M_{K,w}=(F\times[0,1])/((x,1)\sim(f^w(x),0))$. The time circle $\{q\}\times S^1$ in the filling solid torus $D_{\mathrm{out}}\times S^1$ represents a nonzero class in $H_1(X_D;\Q)$ under the inverse identification. It is a longitude of that solid torus.
\end{enumerate}
\end{proposition}

\begin{proof}
Orientability of $X$ holds by Lemma~\ref{lem:orientation}(3), and $X_D$ is compact. Removing the locally flat disk leaves a connected space, since in each flat box its complement is connected and dense. This space retracts onto $X_D$, which therefore has finite CW homotopy type by \cite[Theorem~3.16(2) and Lemma~5.8]{FNOP2025}. By excision on $(X,X_D)$ using $\nu(D)\cong D\times D^2$, $H_k(X,X_D;\Z)\cong H_k(D\times D^2,D\times S^1;\Z)$ equals $\Z$ for $k=2$ (generated by a normal fiber disk $D_\perp=\{q\}\times D^2$ at $q\in J$, with $\partial D_\perp=\mu_J\subset\partial E_J$) and $0$ for $k\ne 2$. Because $H_2(X;\Q)=0$, the exact sequence of $(X,X_D)$ over $\Q$ gives $H_2(X_D;\Q)=0$ and an injection $H_2(X,X_D;\Q)\cong\Q\langle[D_\perp]\rangle\hookrightarrow H_1(X_D;\Q)$, so $[\mu_J]\ne 0$ in $H_1(X_D;\Q)$. Choose $\alpha\in H^1(X_D;\Q)$ with $\langle\alpha,[\mu_J]\rangle=1$. Under Poincaré--Lefschetz duality on $(X_D,\partial X_D)$ \cite[Theorem~3.43]{Hatcher2002}, we have $H_2(X_D,\partial X_D;\Q)\cong H^2(X_D;\Q)=0$, while $\beta=[X_D,\partial X_D]\frown\alpha\in H_3(X_D,\partial X_D;\Q)$ maps under $H_3(X_D,\partial X_D;\Q)\to H_2(\partial X_D;\Q)\to H_2(\partial X_D,E_J;\Q)\cong H_2(D\times S^1,\partial D\times S^1;\Q)\cong\Q\langle[D\times\{1\}]\rangle$ to $\pm[D\times\{1\}]$. The exact sequence of the triple $(X_D,\partial X_D,E_J)$ therefore gives $H_2(X_D,E_J;\Q)=0$, proving~(1) and showing that $H_1(E_J;\Q)\hookrightarrow H_1(X_D;\Q)$ is injective.

\smallskip
\noindent\emph{Recovering a compact exterior.}
Lemmas~\ref{lem:orientation} and~\ref{lem:monodromy-rigidity} give a homeomorphism $\Phi_w$ from $\operatorname{int}(E_J)$ to the open cyclic cover $(S^3\setminus K)_w$. Its target consists of the compact cyclic exterior $(E_K)_w$ with an infinite torus collar appended. Write $E_0=\Phi_w^{-1}((E_K)_w)$, $T_0=\partial E_0$. Thus $E_J\setminus(\operatorname{int}E_0\cup\partial E_J)$ is $T_0\times[0,\infty)$. No extension of $\Phi_w$ to the missing end is assumed.

Take a closed, sufficiently thin collar of $\partial E_J$ in $E_J$ disjoint from $E_0$ \cite[Proposition~3.42]{Hatcher2002}, and let $T_1$ be its inner boundary. In the infinite product just described, $T_1$ lies inside $T_0\times(0,R)$ for some $R$ so large that the entire level $T_0\times\{R\}$ lies in the thin collar. This follows from compactness of the complement of the open collar in $E_J$. The inclusion of that level into the infinite product factors through the thin collar with $\partial E_J$ removed, which retracts to $T_1$. Thus $\pi_1(T_1)\to\pi_1(T_0\times[0,R])$ is onto and hence an isomorphism between free abelian groups of rank two. The closed bicollared torus $T_1$ is incompressible, and boundary incompressibility is automatic.

For clarity, the product classification of incompressible surfaces applies here in the smooth category. Cut the compact product along $T_1$ and triangulate the two compact three-manifolds, gluing back along their torus boundaries by a PL representative of the gluing map. Such a representative exists by the torus mapping class theorem \cite[Theorem~2.5]{FM2012}, using one reflection for an orientation reversal. Isotopic gluings give homeomorphic pairs by the collar construction. Smooth the resulting PL pair, using product collars at the common surface. Existence and uniqueness of three-dimensional structures identify the smoothed ambient manifold with the usual smooth product \cite[Theorems~3.5(2), 3.6(2a) and their proofs]{FNOP2025}. Now \cite[Proposition~9.3.18, genus one]{Martelli} makes $T_1$ parallel to the level tori. Consequently the region between $T_0$ and $T_1$ is a product. Adding the thin collar gives $E_J$ by adding a finite collar to $E_0$. Absorbing it supplies a homeomorphism $\Psi\colon E_J\to(E_K)_w$.

\smallskip
\noindent\emph{Filling slope.}
The target exterior fibers with page $F_0$ and return $f_0^w$. On its boundary use the basis $(\widetilde\lambda_K,\widetilde\mu_w)$ consisting of the oriented page boundary and the positive time circle. The latter projects to $w$ turns of the knot meridian.

The disk parallel $\gamma_D=\partial D\times\{1\}$ bounds $D\times\{1\}$ in $X_D$, so its image vanishes in $H_1((E_K)_w;\Q)$ by (1). Since $(f_0)_*^S=I$ and $I-(f_0)_*$ is invertible on rational first homology, coprimality implies $I-(f_0)_*^w$ is invertible as well. The Wang sequence gives $H_1((E_K)_w;\Q)=\Q\langle[\widetilde\mu_w]\rangle$ and the boundary kernel is the line generated by $[\widetilde\lambda_K]$. On the boundary torus, $\Psi_*$ preserves primitive integral classes. Hence it sends $[\gamma_D]$ to $\pm[\widetilde\lambda_K]$ and $[\mu_J]$ to $k_0[\widetilde\lambda_K]\pm[\widetilde\mu_w]$ for some integer $k_0$. These signs can be independent.

Thus the boundary map extends across the solid tori. In product coordinates the matrix is realized by $(z,\zeta)\mapsto(z^{\prime}\zeta^{k_0},\zeta^{\prime})$, where the primes indicate identity or complex conjugation according to the two signs. The remaining map acts trivially on first homology, hence is isotopic to the identity by \cite[Theorem~2.5]{FM2012}, and the isotopy extends in a collar. Filling the page boundary gives $M_{K,w}$ because the return is the identity near that boundary. Orient $X$ to preserve the boundary orientation under this homeomorphism. The time circle corresponds in $H_1(X_D;\Q)$ to $\pm[\mu_J]\ne 0$, as claimed.
\end{proof}

\section{Cyclic and class-two nilpotent covers}\label{sec:covers}

Fix $(X_D,\partial X_D\cong M_{K,w})$ from Proposition~\ref{prop:closed-exterior} with $m\ge 1$ and $\gcd(w,S)=1$. Place the basepoint $x_0$ in the stationary joining region $P_{\mathrm{join}}\times\{0\}\subset F\times\{0\}\subset M_{K,w}$, write $\Pi=\pi_1(X_D,x_0)$ with path concatenation in traversal order, and let deck transformations act on the left of regular covers of $(X_D,x_0)$ by prepending based loops. Let $\phi_s\colon M_{K,w}\to M_{K,w}$ ($s\in\R$) be the lifted unit-speed phase flow of $(F,f^w)$, so $\phi_1(x)=f^w(x)$ for $x\in F$, and let $\mu_w\in\Pi$ denote a backward time loop, homologous to the inverse of the time circle in Proposition~\ref{prop:closed-exterior}(2) by a path in the fixed connector and outer cap. It is represented by $u\mapsto\phi_{-u}(x_0)$ ($u\in[0,1]$).

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  >=Latex,
  font=\small,
  box/.style={draw, rounded corners=2pt, thick, minimum height=7.5mm, inner xsep=7pt, fill=white}
]
  \node[box] (W) {$W$ (principal $G$-cover)};
  \node[box, below=10mm of W] (Z) {$Z$ (infinite cyclic $\Z$-cover)};
  \node[box, below=10mm of Z] (XD) {$X_D$ ($H_2(X_D;\Q)=0$, index $c$)};

  \node[box, right=18mm of W] (dW) {$\partial W = Y\times\R \;\rightsquigarrow\; \Sigma$ (cut \& capped)};
  \node[box, right=18mm of Z] (dZ) {$\partial Z = L\times\R$, $L=\coprod_{r=0}^{c-1}F$};
  \node[box, right=18mm of XD] (dXD) {$\partial X_D \cong M_{K,w}$};

  \draw[->, thick] (W) -- node[left] {$G=A\times C$} (Z);
  \draw[->, thick] (Z) -- node[left] {$\langle t\rangle\cong\Z$} (XD);

  \draw[->, thick] (dW.west |- W) -- (W);
  \draw[->, thick] (dZ.west |- Z) -- (Z);
  \draw[->, thick] (dXD.west |- XD) -- (XD);

  \draw[->, thick] (dW) -- node[right] {$G$-cover $Y\to L$} (dZ);
  \draw[->, thick] (dZ) -- node[right] {$\delta(\mu_w)=c>0$} (dXD);
\end{tikzpicture}
\caption{Two-stage covering tower over the compact disk exterior $X_D$ and its boundary mapping torus $M_{K,w}$, accommodating arbitrary $H_1(X_D;\Q)$ via the finite $(T^{cS}-1)^{j_0}$-truncated quotient $A$ and positive meridian value $c\ge 1$.}\label{fig:cover-tower}
\end{figure}

\begin{lemma}[Truncated class-two nilpotent cover]\label{lem:truncated-cover}
Since $[\mu_w]\ne 0$ in $H_1(X_D;\Q)$, choose a surjective homomorphism $\delta\colon\Pi\twoheadrightarrow\Z$ with $c=\delta(\mu_w)>0$, pick $t\in\Pi$ with $\delta(t)=1$ so $\Pi=\Gamma\rtimes\langle t\rangle$ ($\Gamma=\ker\delta$), and let $Z\to X_D$ be the connected $\Z$-cover with $\pi_1(Z,\tilde{x}_0^Z)=\Gamma$ (Figure~\ref{fig:cover-tower}). Here $c$ is the chosen meridian value. It is the meridian index in the free quotient if that quotient has rank one. The following hold.
\begin{enumerate}
  \item Lifting $\phi_s$ identifies $\partial Z\cong L\times\R$, where $L=\coprod_{r=0}^{c-1}F_r^Z$ consists of $c$ copies $F_r^Z=t^r\cdot F_0^Z$ of $F$. The deck generator $t$ acts on $L\times\R$ by $(y,s)\mapsto(t\cdot y,s)$ on $F_r^Z$ ($0\le r\le c-2$) and $(t^{c-1}\cdot x^\#,s)\mapsto((f^w(x))^\#,s-1)$ on $F_{c-1}^Z$. Write $D_w\colon L\to L$ for the resulting first-coordinate homeomorphism, so $D_w^c=\coprod_{r=0}^{c-1}f^w$.
  \item There exists a prime $p>\max(3,S)$ with $p\equiv -1\pmod{cS}$ such that for $k=\F_p$ we have $H_2(X_D;k)=0$, $H^2(X_D;k)=0$, and $H_2(X_D,E_J;k)=0$.
  \item Let $M=H_1(Z;k)$ with deck automorphism $T=t_*$, and put $b=T^{cS}-\mathrm{id}_M$. There exists $j_0\ge 1$ such that the finite $k$-vector space $A=M/b^{j_0}M$ (with induced automorphism $\bar{T}$) has the property that the pullback $r_A\colon A^*\hookrightarrow M^*=H^1(Z;k)\to H^1(L;k)$ has image equal to the full restriction image $P_Z=\im(H^1(Z;k)\to H^1(L;k))$.
  \item Let $U=\bigwedge^2\bar{T}$ on $\bigwedge^2 A$, let $E\colon\bigwedge^2 A\to C$ be the Fitting primary projection onto the generalized $1$-eigenspace $C=\ker((U-\mathrm{id})^N)$ ($N=\dim_k\bigwedge^2 A$) along $\im((U-\mathrm{id})^N)$, and equip $G=A\times C$ with the nilpotent (class at most two) group law
  \begin{equation}\label{eq:group-G}
    (u,x)\cdot(v,y) = \bigl(u+v,\; x+y+\tfrac{1}{2}E(u\wedge v)\bigr),
  \end{equation}
  acted on via the automorphism $\beta=(\bar{T},U|_C)$. Then the canonical homomorphism $\Pi\to A\rtimes_{\bar{T}}\Z$ (mapping $\Gamma\twoheadrightarrow M\twoheadrightarrow A$ and $t\mapsto(0,1)$) lifts to a homomorphism $\widetilde{\psi}\colon\Pi\to G\rtimes_\beta\Z$ mapping $\Gamma$ surjectively onto $G$ and $t$ to $((0,c_0),1)$ for some $c_0\in C$.
  \item The kernel $\ker\widetilde{\psi}$ defines a connected regular cover $W\to X_D$ that is a principal $G$-cover $W\to Z$ with $\partial W\cong Y\times\R$, where $Y\to L$ is a principal $G$-cover (possibly disconnected), and $\mu_w$ acts on $Y\times\R$ by $(y,s)\mapsto(\ft_w(y),s-1)$ for a homeomorphism $\ft_w\colon Y\to Y$ lifting $D_w^c$ and fixing the based point $\tilde{x}_0^W\in Y$ together with its lifted joining component.
\end{enumerate}
\end{lemma}

\begin{proof}
The nonzero integral class modulo torsion gives a primitive character evaluating positively on it by choosing a suitable basis of the free quotient. On $M_{K,w}$, the Wang sequence, as in Proposition~\ref{prop:closed-exterior}, gives first Betti number one. Thus $\delta|_{\pi_1(M_{K,w})}=-c\cdot(\text{phase degree})$ vanishes on $\pi_1(F)$ and has image $c\Z$, so the restricted cyclic covering of the mapping torus consists of $c$ products $F\times\R$ with chosen time-zero sections $F_r^Z=t^r\cdot F_0^Z$. Prepending $\mu_w$ (which equals $t^c$ in $\Pi/\Gamma$) to a path $\eta_x$ in $F$ from $x_0$ to $x$ first follows $u\mapsto\phi_{-u}(x_0)$ to $(x_0^\#,-1)$; since $\phi_{-1}=f^{-w}$ on $F$, the unique lift of $\eta_x$ in $F_0^Z\times\{-1\}$ starting at $(x_0^\#,-1)$ ends at $((f^w(x))^\#,-1)$, proving~(1). Sliding the return once around the cycle gives $D_w^c$. In copy order $0,\dots,c-1$ the pullback sends $(v_0,\dots,v_{c-1})$ to $(v_1,\dots,v_{c-1},f_w^*v_0)$. In order $c-1,\dots,0$ this is $D_{j,w}$ of Lemma~\ref{lem:spectral-parity} on summand $j$, also for $c=1$.

By Proposition~\ref{prop:closed-exterior}(1), $X_D$ and $E_J$ have finite CW homotopy type with $H_2(X_D;\Q)=0$ and $H_2(X_D,E_J;\Q)=0$, so $H_2(X_D;\Z)$, $H_1(X_D;\Z)_{\mathrm{tors}}$, $H_2(X_D,E_J;\Z)$, and $H_1(X_D,E_J;\Z)_{\mathrm{tors}}$ are finite abelian groups. By Dirichlet's theorem on primes in arithmetic progressions \cite[Theorem~1.1]{DirichletNotes}, since $\gcd(-1,cS)=1$, infinitely many primes satisfy $p\equiv -1\pmod{cS}$; choosing $p>\max(3,S)$ not dividing the orders of those four finite groups yields~(2) by the universal coefficient theorem.

Because $X_D$ has finite CW homotopy type, $M=H_1(Z;k)$ is a finitely generated module over the Noetherian principal ideal domain $\Lambda=k[T,T^{-1}]$. Since $b=T^{cS}-1\ne 0$ in $\Lambda$, the structure theorem over $\Lambda$ decomposes $M=M_b\oplus M_{\mathrm{cop}}\oplus\Lambda^r$, where $M_b$ is the $b$-primary torsion submodule, $b$ acts bijectively on $M_{\mathrm{cop}}$, and $r\ge 0$. Choose $j_0\ge 1$ with $b^{j_0}M_b=0$. Then $A=M/b^{j_0}M\cong M_b\oplus(\Lambda/(b^{j_0}))^r$ is finite-dimensional over $k$ (hence finite), and $M\twoheadrightarrow A$ restricts to an isomorphism on the direct summand $M_b$. On $L$, $(D_w^*)^{cS}=((f^*)^{wS})^{\oplus c}=\mathrm{id}$ by Lemma~\ref{lem:open-book}(3), so $b$ annihilates $H_1(\partial Z;k)\cong H_1(L;k)$ and $\im(H_1(L;k)\to M)\subseteq\ker(b)\subseteq M_b$. Every functional in $M^*$ agrees on $M_b$ with one vanishing on $M_{\mathrm{cop}}\oplus b^{j_0}\Lambda^r$, proving~(3).

In~(4), bilinearity of $E(-\wedge-)$ and $2\in k^\times$ ($p>3$) make $G=A\times C$ an associative group of exponent dividing $p$ with identity $(0,0)$, inverse $-(u,x)$, center $\supset\{0\}\times C$, and commutator $[(u,x),(v,y)]=(0,E(u\wedge v))$. Simple wedges span $\bigwedge^2 A$, so commutators generate $\{0\}\times C$ over the prime field $k$, and $\beta$ is an automorphism because $E$ commutes with $U$. Set $C_i=\ker((U-\mathrm{id})^i|_C)$ for $0\le i\le N$, so $C_N=C$ and $C_0=0$, and put $Q_i=(G/C_i)\rtimes_\beta\Z$. Each quotient $Q_{i-1}\to Q_i$ has central kernel $N_i=C_i/C_{i-1}$ on which $Q_i$ acts trivially ($(\beta-\mathrm{id})C_i\subseteq C_{i-1}$). Attaching cells of dimension $\ge 3$ to a CW model of $X_D$ to form $K(\Pi,1)$ gives an injection $H^2(\Pi;N_i)\hookrightarrow H^2(X_D;N_i)=0$ by~(2). Inductively from $i=N$ down to $i=1$, the pullback of $Q_{i-1}\to Q_i$ along $\Pi\to Q_i$ therefore splits. Since $\widetilde{\psi}(\Gamma)$ surjects onto $A$, its commutators fill $\{0\}\times C$, so $\widetilde{\psi}(\Gamma)=G$; and since $t\mapsto(0,1)$ in $A\rtimes_{\bar{T}}\Z$, $\widetilde{\psi}(t)=((0,c_0),1)$ with $c_0\in C$, which still conjugates $G$ by $\beta$ because $(0,c_0)$ is central in $G$.

In~(5), $\Gamma/\ker\widetilde{\psi}\cong G$ and defines $W\to Z\to X_D$. Pulling back the flow lines of $\partial Z=L\times\R$ gives $\partial W=Y\times\R$ with $Y\to L$ a principal $G$-cover. Repeating the path-lifting calculation of~(1) on $W$ for $\mu_w(u)=\phi_{-u}(x_0)$ from $\tilde{x}_0^W=(y_0,0)$ shows that $\mu_w$ lifts along $\{y_0\}\times[-1,0]$ to $(y_0,-1)$, so $\mu_w\cdot(y,s)=(\ft_w(y),s-1)$ where $\ft_w$ covers $D_w^c$, fixes $y_0=\tilde{x}_0^W$, and fixes the lifted component of $P_{\mathrm{join}}$ containing $y_0$ since $f^w=\mathrm{id}$ on $P_{\mathrm{join}}$.
\end{proof}

\begin{lemma}[Degree-two torsion finiteness and boundary Lagrangians]\label{lem:lagrangian-duality}
In the setting of Lemma~\ref{lem:truncated-cover}, $\dim_k H_2(Z,\partial Z;k)<\infty$ and $\dim_\R H_2(W,\partial W;\R)<\infty$. Consequently, for $(V,H,\mathbb{K})=(Z,L,k)$ and for $(V,H,\mathbb{K})=(W,Y,\R)$, the restriction image $P_V=\im(H^1(V;\mathbb{K})\to H^1(H;\mathbb{K}))$ satisfies $P_V=P_V^\perp$ with respect to the total oriented surface cup pairing on $H$, and is invariant under $D_w^*$ (for $V=Z$) and under $\ft_w^*,G$ (for $V=W$).
\end{lemma}

\begin{proof}
Choose a finite CW homotopy equivalence for $X_D$. From the short exact sequence $0\to C_*(Z;k)\xrightarrow{t-1}C_*(Z;k)\to C_*(X_D;k)\to 0$ and $H_2(X_D;k)=0$ (Lemma~\ref{lem:truncated-cover}(2)), multiplication by $T-1$ is surjective on the finitely generated $\Lambda$-module $H_2(Z;k)$ ($\Lambda=k[T,T^{-1}]$). Over the PID $\Lambda$, no free summand or $(T-1)$-primary summand admits surjection by $T-1$; hence $H_2(Z;k)$ is $\Lambda$-torsion and $\dim_k H_2(Z;k)<\infty$. For a nontrivial finite $p$-group, a central element of order $p$ acts trivially on every simple module in characteristic $p$, since its fixed space is nonzero and invariant. Induction on group order, starting with the trivial group, thus gives a finite filtration of the local system $k[G]$ on $Z$ by trivial one-dimensional factors $k$. In each exact sequence $H_2(Z;M')\to H_2(Z;M'')\to H_2(Z;k)$, degree-$2$ finiteness propagates without referencing $H_1(Z;k)$, yielding $\dim_k H_2(W;k)\le|G|\dim_k H_2(Z;k)<\infty$. Because $\widetilde{\psi}(\Gamma)=G$, choose $\gamma_0\in\Gamma$ with $\widetilde{\psi}(\gamma_0)=(0,-c_0)$ and set $\widehat{t}=\gamma_0 t\in\Pi$; then $\delta(\widehat{t})=1$ and $\widetilde{\psi}(\widehat{t})=((0,0),1)$, so $W/\langle\widehat{t}\rangle$ is the finite $|G|$-sheeted cover of $X_D$ corresponding to $\widetilde{\psi}^{-1}(\{0\}\rtimes\Z)$. Thus $W$ admits a finite free $\Z[\widehat{t},\widehat{t}^{-1}]$-chain complex $C_3\xrightarrow{d_3}C_2\xrightarrow{d_2}C_1$. Because $\dim_k H_2(W;k)<\infty$, the Laurent chain complex tensored with $k(\widehat t)$ is exact at $C_2$, so $\rk_{k(\widehat{t})}(d_3)+\rk_{k(\widehat{t})}(d_2)=\rk(C_2)$. Nonzero determinant minors modulo $p$ remain nonzero over $\R(\widehat{t})$, while $d_2\circ d_3=0$ bounds the sum of ranks by $\rk(C_2)$; hence $\rk_{\R(\widehat{t})}(d_3)+\rk_{\R(\widehat{t})}(d_2)=\rk(C_2)$, giving exactness there over $\R(\widehat t)$ and $\dim_\R H_2(W;\R)<\infty$. Because $H_1(\partial Z;k)\cong H_1(L;k)$ and $H_1(\partial W;\R)\cong H_1(Y;\R)$ are finite-dimensional, exactness of $(V,\partial V)$ yields $\dim_k H_2(Z,\partial Z;k)<\infty$ and $\dim_\R H_2(W,\partial W;\R)<\infty$.

Represent $\delta$ by a map $X_D\to\R/\Z$ agreeing on $\partial X_D$ with $-c$ times the phase, using homotopy extension across a collar. Lift to a height $h\colon Z\to\R$ with $h(tz)=h(z)+1$. It is proper, since $Z$ is the pullback of the real-line cover over the compact base. Pull back along $W\to Z$ to get a proper height on $W$ with $h(\widehat t y)=h(y)+1$. Write $s_V=t$ on $Z$ and $s_V=\widehat t$ on $W$.

Use compactly supported singular cochains, namely those vanishing on simplices outside some compact set. For the relative complex take the kernel of their restriction to $\partial V$. This restriction is surjective by extension by zero on simplices not contained in the boundary. For the interior identification restrict to cochains vanishing in a neighborhood of the boundary. This inclusion into the kernel is a quasi-isomorphism. Use the lift of a compact collar downstairs. Compress a closed subcollar onto $\partial V$ by a proper map properly homotopic to the identity rel boundary. Pullback by this map takes the kernel into the smaller complex, and the prism homotopy preserves the smaller complex since points near the boundary stay near it. For compact $C$ and an open boundary neighborhood $B$, this smaller complex at those supports annihilates $C_*(V\setminus C)+C_*(B)$. Both open sets cover their union. By small-chain subdivision this computes the same cohomology as cochains relative to $(V\setminus C)\cup B$, that is, off the compact interior set $C\setminus B$. Excision of $\partial V$ and passage to the direct limit give $H^*_c(\operatorname{int} V)$, since all compact interior supports arise this way. These identifications are compatible with cup product by ordinary classes and evaluation on the orientation class by naturality.

Let $r$ be the zero-cochain $\mathbf{1}_{\{h\ge0\}}$. Every edge avoiding the compact level $h=0$ has equal values at its endpoints. Thus $dr$ has compact support, and cup product gives
\[
  [dr]\smile-\colon H^2(V,\partial V;\mathbb K)\longrightarrow H_c^3(V,\partial V;\mathbb K).
\]
To see injectivity, suppose $dr\smile a=db$ for an ordinary relative cocycle $a$ and a compactly supported relative cochain $b$. Both $r\smile a-b$ and $(r-1)\smile a-b$ are ordinary relative cocycles. The first vanishes on simplices sufficiently far down the negative end and the second sufficiently far up the positive end. Each therefore evaluates to zero on a basis of $H_2(V,\partial V;\mathbb K)$. Indeed, take a finite basis, choose finite relative cycles representing it and translate them all far enough in the appropriate direction by a common power of $s_V$. This preserves the basis property. By universal coefficients both cocycles are exact, so their difference $a$ is exact.

Applying compact-support Poincaré duality on the interior $\operatorname{int}(V)$ \cite[Theorem~3.35]{Hatcher2002} identifies $H^3_c(V,\partial V;\mathbb{K})\cong H^3_c(\operatorname{int}V;\mathbb{K})\cong H_1(V;\mathbb{K})$, pairing nondegenerately with $H^1(V;\mathbb{K})$. Given $v\in Z^1(H;\mathbb{K})$ (viewed on $\partial V=H\times\R$ via projection) with cochain extension $\bar{v}\in C^1(V;\mathbb{K})$ ($a=d\bar{v}$ representing $\delta^*(v)\in H^2(V,\partial V;\mathbb{K})$) and $u\in Z^1(V;\mathbb{K})$, we have $d(dr\smile\bar{v}\smile u)=-dr\smile a\smile u$. On each line $\{y\}\times\R_s\subset\partial V$, $h(y,s)=-cs+h_0(y)$ has bounded $h_0$ and net step change $-1$ across $r$, independent of $c$ and of the component of $H$. Thus $[dr|_{\partial V}]$ corresponds in $H^0(H;\mathbb K)\otimes H_c^1(\R;\mathbb K)$ to the constant $-1$ times the positive generator. Evaluate the cochain identity above on the locally finite relative fundamental class. Only finitely many simplices contribute to each compactly supported expression. The boundary identity and the product formula for $H\times\R$ therefore give the duality pairing of $dr\smile\delta^*(v)$ with $u$ as $\pm\int_H v\smile u|_H$ (with one common sign across all components of $H$, all inheriting their orientation from $M_{K,w}$). Thus $v\in P_V^\perp$ if and only if $dr\smile\delta^*(v)=0$, if and only if $\delta^*(v)=0$, if and only if $v\in P_V$. Naturality of restriction gives deck invariance.
\end{proof}

\section{Root longitude holonomy and the holomorphic trace contradiction}\label{sec:trace}

Keep the notation of Sections~\ref{sec:fiber}--\ref{sec:covers}, assuming toward a contradiction that some net signed multiplicity $a_{i_*}\ne 0$ ($m\ge 1$). In $H^1(L;k)$, each summand occurrence $j\in\{1,\dots,m\}$ contributes the $c$-copy orthogonal summand $V_j^{\oplus c}$ preserved by $D_w^*$. As in Definition~\ref{def:algebraic-sum}, the type list is pairwise distinct.

\begin{lemma}[Root longitude holonomy and unbalanced line selection]\label{lem:root-holonomy}
For each occurrence $j\in\{1,\dots,m\}$, let $\eta_j\in\bigwedge^2 A$ be the pullback along $r_A\colon A^*\to H^1(L;k)$ of the total cup form on $V_j^{\oplus c}$, and let $z_j\in G$ be the holonomy in $G$ of the positively oriented root longitude $\lambda_j=\partial F_{j,0}$ (in copy $0$). Then:
\begin{enumerate}
  \item $z_j=(0,-\eta_j/c)\in\{0\}\times C^{\beta=\mathrm{id}}$ is central in $G\rtimes_\beta\Z$, and $z_j\ne 0$.
  \item Whenever $z_{j'}\in k^\times z_j$ for $j'\ne j$, we have $z_{j'}=-z_j$ and $i_{j'}=i_j$; in particular, at most two occurrences lie on any line $k z_j$.
  \item Because some $a_{i_*}\ne 0$, there exists an occurrence $i\in\{1,\dots,m\}$ such that every occurrence $j$ with $z_j\in k^\times z_i$ satisfies $\varepsilon_j=\varepsilon_i$ and $i_j=i_i$.
\end{enumerate}
\end{lemma}

\begin{proof}
In copy $0$ of the punctured summand page $F_{j,0}\subset F_0^Z$, choose a standard symplectic handle basis $a_1,b_1,\dots,a_g,b_g$ ($[a_s]\cdot[b_s]=1$) so that $\lambda_j=\partial F_{j,0}$ is conjugate in $\pi_1(F_0^Z)$ to $\bigl(\prod_{s=1}^{g}[a_s,b_s]\bigr)^{-1}$ ($[a,b]=aba^{-1}b^{-1}$, obtained by deleting an oriented disk from the standard $4g$-gon). Let $\bar{a}_s,\bar{b}_s\in A$ be the images of $[a_s],[b_s]$, and set $v_j=\sum_{s=1}^{g}\bar{a}_s\wedge\bar{b}_s\in\bigwedge^2 A$. For any $\xi,\xi'\in A^*$, $\langle\xi\wedge\xi',v_j\rangle=\int_{\widehat F_{j,0}}r_A(\xi)\smile r_A(\xi')$, where each restricted class is extended uniquely in cohomology to the surface $\widehat F_{j,0}$ capped at its single boundary. Thus $v_j$ pulls back the cup form of copy $0$ of $V_j$. In $G$, central commutators are invariant under conjugation, so~\eqref{eq:group-G} evaluates the holonomy of $\lambda_j$ as $(0,-E(v_j))$. Under $U=\bigwedge^2\bar{T}$, $v_j,Uv_j,\dots,U^{c-1}v_j$ pull back the cup forms of copies $0,\dots,c-1$ of $V_j$, summing to $\eta_j$, and $U^c v_j=v_j$ because $f^w$ preserves the symplectic form on $H_1(F_{j,0};k)$. Since $p\nmid c$, $X^c-1$ is separable over $k$, so $U$ is semisimple on $W_{v_j}=\operatorname{span}_k\{v_j,\dots,U^{c-1}v_j\}$ and the Fitting projection $E|_{W_{v_j}}$ coincides with the cyclic average $\frac{1}{c}\sum_{r=0}^{c-1}U^r$, giving $E(v_j)=\eta_j/c\in C^{U=\mathrm{id}}$ and $z_j=(0,-\eta_j/c)$, which is fixed by $\beta$ and therefore central in $G\rtimes_\beta\Z$. In every other copy the longitude is a deck translate, with holonomy obtained by applying a power of $\beta$. Choices of lifts conjugate the holonomy in $G$. Thus in every copy the stabilizer of each lifted longitude circle is exactly $\langle z_j\rangle$, by path lifting.

Suppose $\sum_{j=1}^{m}\alpha_j\eta_j=0$ in $\bigwedge^2 A$ ($\alpha_j\in k$). By Lemma~\ref{lem:truncated-cover}(3), $\im(r_A)=P_Z$. Hence for any $u=r_A(\xi)$ and $u'=r_A(\xi')$ in $P_Z$,
\[
  \int_L \Bigl(\sum_{j=1}^{m}\alpha_j u|_{V_j^{\oplus c}}\Bigr)\smile u'
  = \sum_{j=1}^{m}\alpha_j\langle\xi\wedge\xi',\eta_j\rangle = 0,
\]
so scaling each $V_j^{\oplus c}$ by $\alpha_j$ maps $P_Z$ into $P_Z^\perp=P_Z$ (Lemma~\ref{lem:lagrangian-duality}). Applying Lagrange interpolation polynomials in this diagonal operator shows that for every scalar $\gamma\in k$, orthogonal projection onto $V_{(\gamma)}=\bigoplus_{\{j:\alpha_j=\gamma\}}V_j^{\oplus c}$ maps $P_Z$ into $P_Z$; by mutual orthogonality of the summands $V_{(\gamma)}$, $P_{(\gamma)}=P_Z\cap V_{(\gamma)}$ is a $D_w^*$-invariant Lagrangian in $V_{(\gamma)}$. Symplectic duality identifies $V_{(\gamma)}/P_{(\gamma)}\cong P_{(\gamma)}^*$ with contragredient operator $((D_w^*|_{P_{(\gamma)}})^{-1})^*$, while $p\equiv -1\pmod{cS}$ implies that Frobenius $\lambda\mapsto\lambda^p=\lambda^{-1}$ pairs each eigenvalue $\lambda\in\mu_{cS}(\bar{k})$ on the $k$-defined space $P_{(\gamma)}$ with $\lambda^{-1}$ of equal multiplicity. Thus every eigenvalue of $D_w^*$ on $V_{(\gamma)}$ has \emph{even} multiplicity.

By Lemma~\ref{lem:spectral-parity}, $V_j^{\oplus c}$ has nonzero mod-$2$ eigenvalue parity for every $j$. Therefore no scalar $\gamma\in k$ can occur at a single index: if $\{j:\alpha_j=\gamma\}=\{j_0\}$, $V_{(\gamma)}=V_{j_0}^{\oplus c}$ would have all eigenvalue multiplicities even, a contradiction. Taking $\alpha_{j_0}=1$ and $\alpha_j=0$ ($j\ne j_0$) shows $\eta_{j_0}\ne 0$, hence $z_{j_0}\ne 0$, finishing~(1).

If $z_{j'}=\lambda z_j$ ($j'\ne j$, $\lambda\in k^\times$), then $(-\lambda)\eta_j+1\cdot\eta_{j'}=0$. Since the nonzero coefficient $1$ cannot occur at the single index $j'$, it must equal the only other nonzero coefficient $-\lambda$, forcing $\lambda=-1$ ($z_{j'}=-z_j$). Moreover, $V_{(1)}=V_j^{\oplus c}\oplus V_{j'}^{\oplus c}$ has even eigenvalue multiplicities, so $V_j^{\oplus c}$ and $V_{j'}^{\oplus c}$ have identical mod-$2$ spectral parity, whence $i_{j'}=i_j$ by Lemma~\ref{lem:spectral-parity}. A third index $j''$ on $k^\times z_j$ would satisfy both $z_{j''}=-z_j$ and $z_{j''}=-z_{j'}=+z_j$, impossible since $2z_j\ne 0$ ($p>3$), proving~(2).

Finally, partition $\{1,\dots,m\}$ by the projective lines $k^\times z_j$. By~(2), each line contains either one occurrence or two occurrences of the same unsigned type $K_{i_j}$. If every two-element line contained opposite signs $\pm 1$ and no one-element line existed, every net count $a_r$ would vanish, contrary to $a_{i_*}\ne 0$. Hence some line $k^\times z_i$ has aligned signs $\varepsilon_j=\varepsilon_i$, proving~(3).
\end{proof}

\begin{proposition}[Cut-and-capped surface, Hodge reality, and Eichler contradiction]\label{prop:eichler-contradiction}
Under the hypotheses of Lemma~\ref{lem:root-holonomy}, no occurrence $i$ as in Lemma~\ref{lem:root-holonomy}(3) can exist; consequently $a_r=0$ for every $r\in\{1,\dots,n\}$.
\end{proposition}

\begin{proof}
Identify $\{0\}\times C$ with $C$. Let $Y_{\mathrm{cut}}$ be obtained by removing from $Y$ the preimages of all open interpolating collars of $L$, and cap every boundary circle of $Y_{\mathrm{cut}}$ with a smooth two-disk to form a closed smooth oriented surface $\Sigma$ (generally disconnected). In $H^1(Y;\R)$, let $J\subset H^1(Y;\R)$ be spanned by the Poincaré duals of the disjoint lifted collar core circles; $J$ is isotropic, excision identifies $J=\ker(H^1(Y;\R)\to H^1(Y_{\mathrm{cut}};\R))$, and $J^\perp$ consists of classes restricting trivially to every rim circle. By Mayer--Vietoris across the collars and surjectivity of $H^0(\text{caps};\R)\to H^0(\text{rims};\R)$, both $J^\perp/J$ and $H^1(\Sigma;\R)$ identify with $\ker(H^1(Y_{\mathrm{cut}};\R)\to H^1(\partial Y_{\mathrm{cut}};\R))$, and extending differential forms supported away from $\partial Y_{\mathrm{cut}}$ by zero across the collars and caps shows that this isomorphism preserves cup pairings (every class in the kernel has a representative of this kind by exactness on the boundary collars). This argument does not require independence of the core classes. Since $P_W=P_W^\perp$ by Lemma~\ref{lem:lagrangian-duality}, we have $(P_W\cap J^\perp)^\perp=P_W+J$, so
\[
  \mathcal{L} = \bigl((P_W\cap J^\perp)+J\bigr)/J \subset J^\perp/J \cong H^1(\Sigma;\R)
\]
is a $(\ft_w^*,G)$-invariant real Lagrangian subspace ($\mathcal{L}=\mathcal{L}^\perp$).

Downstairs on $L_{\mathrm{cut}}$, $(D_w^c)^S=\coprod(f^{wS})|_{F_{\mathrm{cut}}}=\mathrm{id}$ by Lemma~\ref{lem:open-book}(2), so $\ft_w^S$ only permutes each finite $|G|$-point fiber over $L_{\mathrm{cut}}$; hence $\ft_w|_{Y_{\mathrm{cut}}}$ has finite order. Choose a power $R=p^{2d+1}$ ($d\ge 1$) so large that $\ft_w^R|_{Y_{\mathrm{cut}}}$ has order $\ell$ coprime to $p$. Since $\gcd(w,S)=1$, select $k'\in\{1,\dots,S\}$ with $k'w\equiv 1\pmod{S}$; then $\ft_w^{Rk'}|_{Y_{\mathrm{cut}}}$ has order $\ell'\mid\ell$, so $\gcd(\ell',p)=1$. With $i$ chosen by Lemma~\ref{lem:root-holonomy}(3), define
\begin{equation}\label{eq:map-g}
  w_{\mathrm{deck}} = \frac{p-1}{2}\, z_i \in C\setminus\{0\},
  \qquad
  g = w_{\mathrm{deck}}\circ \ft_w^{R k'} \colon Y_{\mathrm{cut}}\longrightarrow Y_{\mathrm{cut}}.
\end{equation}
Use on $Y$ the smooth structure lifted from the page covering. Because $z_i$ is central in $G\rtimes_\beta\Z$ (Lemma~\ref{lem:root-holonomy}(1)), $w_{\mathrm{deck}}$ commutes with $\ft_w$. In product collar coordinates near $\partial Y_{\mathrm{cut}}$, both $w_{\mathrm{deck}}$ and $\ft_w^{Rk'}$ act by rigid angular rotations of boundary circles; extending them radially to the added cap disks turns $g$ into a smooth orientation-preserving periodic diffeomorphism of $\Sigma$. On $Y_{\mathrm{cut}}$, $g^{\ell'}=w_{\mathrm{deck}}^{\ell'}$ is a non-identity element of $G$ (as $\gcd(\ell',p)=1$ and $\operatorname{ord}(w_{\mathrm{deck}})=p$) and therefore acts \emph{freely} on $Y_{\mathrm{cut}}$. In particular, $g$ is not the identity on any component of $\Sigma$, and $\Fix(g)$ is contained in the set of cap centers.

Which caps of $\Sigma$ are preserved by $g$? Downstairs, $(D_w^c)^{Rk'}$ applies $f^{Rk'w}$ on each of the $c$ copies of $F$; since $\gcd(R,S)=\gcd(k'w,S)=1$, no non-root collar (each lying in an $f$-cycle of size $n_{j,r}\ge 2$ dividing $S$, Lemma~\ref{lem:open-book}(2)) returns to itself under $f^{Rk'w}$. Hence every $g$-invariant cap lies over a root collar $A_j$ of some occurrence $j$. If $g$ preserves a cap over $A_j$, then $g^{\ell'}=w_{\mathrm{deck}}^{\ell'}$ preserves its rim circle; the $G$-stabilizer of a lifted rim circle over $A_j$ is $\langle z_j\rangle$, so $w_{\mathrm{deck}}^{\ell'}\in\langle z_j\rangle$, whence $z_i\in\langle w_{\mathrm{deck}}^{\ell'}\rangle=\langle z_j\rangle$, giving $z_j\in k^\times z_i$ and thus $z_j=\pm z_i$, $\varepsilon_j=\varepsilon_i$, and $i_j=i_i$ by Lemma~\ref{lem:root-holonomy}(2)--(3). Moreover, because $P_{\mathrm{join}}$ and $A_j\cap\text{shell}$ lie on distinguished downstairs pieces, invariance of either lifted rim of a lifted root collar forces invariance of that lifted collar and of its opposite rim, and on each invariant cap $g^{\ell'}=w_{\mathrm{deck}}^{\ell'}$ acts by a nontrivial order-$p$ rotation fixing only the cap center. At least one invariant lifted root collar exists: in copy $0$, lift a path in $P_{\mathrm{join}}$ from the $\ft_w$-fixed basepoint $\tilde{x}_0^W$ (Lemma~\ref{lem:truncated-cover}(5)) to the joining rim of $A_i$; its endpoint is fixed by $\ft_w$ (hence by $\ft_w^{Rk'}$), while $w_{\mathrm{deck}}\in\langle z_i\rangle$ stabilizes that lifted rim.

Compute the two fixed-point rotation turns on any $g$-invariant lifted root collar $\widetilde{A}$ over $A_j$. Since $\operatorname{ord}(z_j)=p$, $\widetilde{A}\cong(\R/\Z)_{\tilde{x}}\times[0,1]_s$ covers $A_j=(\R/\Z)_x\times[0,1]_s$ via $x=p\tilde{x}\pmod{1}$, with both $w_{\mathrm{deck}}$ and $\ft_w^{Rk'}$ preserving $\widetilde{A}$ because $g^{\ell'}=w_{\mathrm{deck}}^{\ell'}$ already identifies its $\langle z_j\rangle$-stabilizer and invariance of the rim under $g$ then gives invariance under $\ft_w^{Rk'}$. Here we use the same formula for the map on uncut $Y$. Only its restriction to the cut pieces has been asserted to be periodic. At the joining rim $s=0$, $\ft_w^{Rk'}|_{s=0}$ lifts $\mathrm{id}$ and has order dividing $\gcd(\ell',p)=1$, so $\ft_w^{Rk'}|_{s=0}=\mathrm{id}$. Across $s\in[0,1]$, $\ft_w^{Rk'}$ lifts $(x,s)\mapsto(x+Rk'w B_j\rho(s),s)$ continuously from $0$ at $s=0$, hence acts by $\tilde{x}\mapsto\tilde{x}+\frac{R}{p}(k'w)B_j\rho(s)\pmod{1}$. Because $p\equiv -1\pmod{cS}$, we have $R/p=p^{2d}\equiv 1\pmod{S}$, while $k'w\equiv 1\pmod{S}$ and $a_{j,h_j}b_{j,h_j}\mid S$; thus $\frac{R}{p}(k'w)B_j\equiv B_j\pmod{1}$. Meanwhile, one downstairs turn of $x$ shifts by $\pm z_j$, so $w_{\mathrm{deck}}=\pm\frac{p-1}{2}z_j$ shifts $\tilde{x}$ by $u_{\widetilde{A}}\in\{\frac{p-1}{2p},\frac{p+1}{2p}\}$. Because $(\tilde{x},s)$ is positively oriented on $\widetilde{A}$, outward-normal-first boundary matching equips the joining cap (occupying the $s\ge 0$ side of $0$, outward cap normal $-\partial_s$) with positively oriented angle $+\tilde{x}$ and the shell cap (occupying the $s\le 1$ side of $1$, outward cap normal $+\partial_s$) with positively oriented angle $-\tilde{x}$. The two cap-center turns of $g$ are therefore
\begin{equation}\label{eq:cap-turns}
  \theta_{\mathrm{join}} = u_{\widetilde{A}} \pmod{1},
  \qquad
  \theta_{\mathrm{shell}} = -\bigl(u_{\widetilde{A}} + B_j\bigr) \pmod{1}.
\end{equation}

Average a smooth Riemannian metric on $\Sigma$ (chosen Euclidean near all cap centers) over $\langle g\rangle$, making $g$ biholomorphic for the induced oriented complex structure on $\Sigma=\bigsqcup_\alpha\Sigma_\alpha$. Under Hodge decomposition $H^1(\Sigma;\C)=H^{1,0}(\Sigma)\oplus H^{0,1}(\Sigma)$ \cite[\S19, Theorem~19.14]{Forster}, any nonzero $\omega\in H^{1,0}(\Sigma)$ satisfies $\frac{i}{2}\int_\Sigma\omega\wedge\bar{\omega}>0$ (summing nonnegative contributions, at least one positive). For the complexified $g^*$-invariant Lagrangian $\mathcal{L}_\C=\mathcal{L}\otimes_\R\C$, any $\bar{\omega}\in\mathcal{L}_\C\cap H^{0,1}(\Sigma)$ also satisfies $\omega\in\mathcal{L}_\C$ by conjugation invariance, hence $\int_\Sigma\omega\wedge\bar{\omega}=0$ by isotropy, forcing $\omega=0$. Since $\dim_\C\mathcal{L}_\C=\dim_\R\mathcal{L}=\dim_\C H^{1,0}(\Sigma)$, Hodge projection $\mathcal{L}_\C\to H^{1,0}(\Sigma)$ is a $g^*$-equivariant $\C$-linear isomorphism, so
\[
  \tr_\C\bigl(g^*\mid H^{1,0}(\Sigma)\bigr)
  = \tr_\C\bigl(g^*\mid\mathcal{L}_\C\bigr)
  = \tr_\R\bigl(g^*\mid\mathcal{L}\bigr) \in \R.
\]
Permuted components of $\Sigma$ contribute neither trace nor fixed points. On each $g$-invariant component of genus $\ge 1$, Tanabe's Eichler trace formula \cite[p.~393, (1)]{Tanabe2017} gives $\tr_\C(g^*\mid H^{1,0})=1+\sum_x \lambda_x/(1-\lambda_x)$ over its fixed points, where $\lambda_x=e^{2\pi i\theta_x}$ for the local turn $\theta_x\notin\Z$; on an invariant sphere ($H^{1,0}=0$), a non-identity periodic conformal automorphism has two fixed points with reciprocal multipliers $\lambda,\lambda^{-1}$. Since $2\operatorname{Im}(\frac{e^{2\pi i\theta}}{1-e^{2\pi i\theta}})=\cot(\pi\theta)$, taking twice the imaginary part over all of $\Sigma$ yields
\begin{equation}\label{eq:cot-zero}
  \sum_{x\in\Fix(g)} \cot(\pi\theta_x) = 0.
\end{equation}
Yet $p\ge 5$ implies $\frac{2}{5}\le u_{\widetilde{A}}\le\frac{3}{5}$, and $0<|B_j|\le\frac{1}{6}$ implies $u_{\widetilde{A}}+B_j\in[\frac{7}{30},\frac{23}{30}]\subset(0,1)$. Because $\cot(\pi t)$ is strictly decreasing on $(0,1)$,~\eqref{eq:cap-turns} shows that every invariant lifted root collar contributes
\[
  \cot(\pi u_{\widetilde{A}}) + \cot\bigl(-\pi(u_{\widetilde{A}}+B_j)\bigr)
  = \cot(\pi u_{\widetilde{A}}) - \cot\bigl(\pi(u_{\widetilde{A}}+B_j)\bigr),
\]
which has strict sign $\sgn(B_j)=\varepsilon_j=\varepsilon_i$. Summing at least one such pair contradicts~\eqref{eq:cot-zero}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:open-vanishing}]
If $m=0$, every sum $a_i$ in~\eqref{eq:signed-sum} is empty and equals $0$. If $m\ge 1$, the homeomorphism $\Phi$ in~\eqref{eq:open-homeo} is a covering map of degree $w=1$, satisfying $\gcd(1,S)=1$ and condition~(b) of Theorem~\ref{thm:covering}; Proposition~\ref{prop:closed-exterior}, Lemma~\ref{lem:truncated-cover}, Lemma~\ref{lem:lagrangian-duality}, Lemma~\ref{lem:root-holonomy}, and Proposition~\ref{prop:eichler-contradiction} prove $a_i=0$ for all $i\in\{1,\dots,n\}$.
\end{proof}

\section{Ribbon realization, concordance consequences, and sharpness}\label{sec:converse-sharpness}

We establish the constructive ribbon converse, completing Theorems~\ref{thm:classification} and~\ref{thm:covering} and Corollary~\ref{cor:concordance-groups}, and verify the sharpness examples of Proposition~\ref{prop:sharpness}.

\begin{lemma}[Smooth ribbon disk for balanced sums]\label{lem:ribbon-converse}
If $L_1,\dots,L_m$ ($m\ge 0$) are algebraic knots and $\varepsilon_1,\dots,\varepsilon_m\in\{+1,-1\}$ satisfy condition~(6) of Theorem~\ref{thm:classification}, then $K=\operatorname*{\#}_{j=1}^{m}\varepsilon_j L_j$ bounds a smooth ribbon disk in $B^4$ whose image is properly locally flat.
\end{lemma}

\begin{proof}
Omit any summands isotopic to $U$ (which do not change the oriented isotopy class of $K$). By condition~(6), the remaining summands partition into pairs of opposite sign and identical oriented isotopy type; since connected sum of oriented knots in $S^3$ is commutative and associative up to smooth isotopy, $K$ is smoothly isotopic to $J\cs(-J)$ for a smooth knot $J\subset S^3$ (with $J=U$ if no nontrivial summands remain). For the standard representative when $J=U$, the equatorial disk $d_0(z)=(z,0)$ ($|z|\le 1$) is smooth, transverse to $S^3$, properly locally flat, and has $r^2(d_0(z))=|z|^2$, whose sole interior critical point $z=0$ has positive-definite Hessian $2I_2$ (Morse index $0$).

Here is a direct construction for general $J$, cf.~\cite[Proposition~1.6]{Ray2021}. Delete a small standard ball--arc pair from $(S^3,J)$ and write the remaining tangle as a properly embedded arc $\gamma\colon[-1,1]\to B^3$, radial near its endpoints. Arrange that it avoids the origin, and perturb in its interior so that $q(v)=\|\gamma(v)\|^2$ is Morse there. Indeed one may perturb $q$ by an arbitrarily small smooth perturbation supported away from the ends and rescale the radius of $\gamma$ accordingly, preserving embeddedness. The endpoint derivatives are nonzero. In the round ball of $\R^3\times\R$ take
\[
  (v,u)\longmapsto(\gamma(v),u),\qquad q(v)+u^2\le1.
\]
The parameter region is a smooth disk. To see this, rescale the vertical coordinate of the unit disk by $\sqrt{(1-q(v))/(1-v^2)}$, which extends smoothly and positively at the endpoints because both zeros are simple. The gradient of $q(v)+u^2$ is nonzero on the boundary, so the disk is transverse to the sphere. The equatorial sphere $u=0$ splits the boundary knot into the two lifts of the tangle in opposite hemispheres. Projection of each open hemisphere onto $\operatorname{int} B^3$ identifies the tangle there with $\gamma$. In a collar of the equator the ends are radial and hence standard, so the projections can equally be replaced by radial diffeomorphisms of closed balls agreeing with projection off the collar. Reflection in $u=0$ interchanges the two arcs, which the boundary traverses in opposite directions. Closing each with a trivial arc gives $J$ and $-J$. The interior critical points have $u=0$, $q'(v)=0$, with Hessian $\operatorname{diag}(q''(v),2)$, so none is a maximum.

Finally apply a level-preserving ambient isotopy on an outer spherical collar, interpolating smoothly from the identity on its inner side to the desired isotopy endpoint on $S^3$. This handles any representative $K$, including an arbitrary unknot. The smooth transverse disk is properly locally flat by submanifold charts.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:classification} and Theorem~\ref{thm:covering}]
In Theorem~\ref{thm:classification}, $(5)\Rightarrow(4)\Rightarrow(3)\Rightarrow(2)\Rightarrow(1)$ follows by forgetting the Morse condition, smoothness, standardness of $B^4$ ($H_k(B^4;\Q)=0$ for $k\ge 1$), and restricting $\partial X\xrightarrow{\cong}S^3$ to $\partial X\setminus J\xrightarrow{\cong}S^3\setminus K$. For $(1)\Rightarrow(6)$, discard any $L_j$ isotopic to $U$ and collect the remaining summands by distinct nontrivial oriented algebraic knot types $K_1,\dots,K_n$; Theorem~\ref{thm:open-vanishing} forces every net count to vanish. Lemma~\ref{lem:ribbon-converse} gives $(6)\Rightarrow(5)$.

For Theorem~\ref{thm:covering}, group the distinct nontrivial oriented algebraic knot types occurring among $K_1,\dots,K_n$ as $\widetilde{K}_1,\dots,\widetilde{K}_{n'}$. If $n'=0$, set $N=1$; every nontrivial multiplicity is vacuously $0$ and $K$ is isotopic to $U$, which bounds a smooth ribbon disk by Lemma~\ref{lem:ribbon-converse}. If $n'\ge 1$, take $N\ge 6$ to be the least common multiple of all stage products $n_{\alpha,r-1}b_{\alpha,r}$ across $\widetilde{K}_1,\dots,\widetilde{K}_{n'}$; for any signed sum $K$ built from $K_1,\dots,K_n$, omitting $U$-summands gives a nonempty sum (unless all summands are $U$, already covered) whose period $S$ in~\eqref{eq:period-S} divides $N$, so $\gcd(w,N)=1\Rightarrow\gcd(w,S)=1$. Proposition~\ref{prop:closed-exterior}, Lemmas~\ref{lem:truncated-cover}--\ref{lem:root-holonomy}, and Proposition~\ref{prop:eichler-contradiction} force all net signed counts of $\widetilde{K}_1,\dots,\widetilde{K}_{n'}$ to vanish, and Lemma~\ref{lem:ribbon-converse} supplies the smooth ribbon disk.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:concordance-groups}]
Suppose a signed sum as in Definition~\ref{def:algebraic-sum} represents zero in $\CQ$. Take a rational homology cobordism $W$ and a proper locally flat annulus from $U$ to that sum. Glue a standard four-ball with its equatorial disk to the incoming end. Locally flat boundary charts give a locally flat seam, since one may match the boundary charts of the pair by extending their transition across a product half-collar. This produces a proper locally flat disk in $X=W\cup_{S^3_0}B^4$ with the required outgoing boundary. Excision with collars identifies $H_*(X,B^4;\Q)$ with $H_*(W,S^3_0;\Q)=0$. Thus $X$ is a rational homology four-ball. Theorem~\ref{thm:classification}$(2)\Rightarrow(6)$ kills every coefficient, and the two natural maps are surjective on the indicated generated subgroups. A relation in either earlier group maps to a relation in $\CQ$, giving the other assertions.
\end{proof}

\begin{example}[Non-locally-flat cone]\label{ex:cone}
The radial cone on $T_{2,3}$ in $B^4$ is a properly embedded topological disk, locally flat off the origin. In each round ball about the origin its complement retracts onto a scaled trefoil complement. Inclusion between two such complements induces an isomorphism on fundamental groups. This group is nonabelian. Indeed the two solid tori separated by the knot torus meet in the exterior along an annulus, whose core winds two and three times in the respective solid tori. Van Kampen gives $\langle x,y\mid x^2=y^3\rangle$, which maps onto $S_3$ by a transposition and a three-cycle. If the vertex were flat, one could sandwich a flat coordinate ball between two round balls. The induced isomorphism would factor through the cyclic group of the flat complement, an impossibility.
\end{example}

\begin{example}[Cuspidal cubic in punctured $\CP^2$]\label{ex:cusp}
Let $C=\{[x:y:z]\in\CP^2:y^2z=x^3\}$, parametrized bijectively via $[s:t]\mapsto[s^2t:s^3:t^3]$. On the affine chart $z=1$ ($t=1$), $s\mapsto(s^2,s^3)$ has isolated singularity at $(0,0)$ and intersects $\{|x|^2+|y|^2=\rho^2\}$ ($\rho\in(0,1)$) transversely in a positive representative of $T_{2,3}$ ($|s|^4+|s|^6=\rho^2$ fixes $|s|>0$ uniquely); at $[0:1:0]$ ($s=1,t=0$) in chart $y=1$, $t\mapsto(t,t^3)$ is smooth immersive. Deleting the open ball $U_\rho=\{[x:y:1]:|x|^2+|y|^2<\rho^2\}$ yields a smooth compact oriented four-manifold $X=\CP^2\setminus U_\rho\simeq\CP^1$ with $\partial X\cong S^3$, $H_1(X;\Q)=H_3(X;\Q)=0$, and $H_2(X;\Q)\cong\Q$, containing the smooth proper disk $D=C\setminus U_\rho$ with boundary $T_{2,3}$. The indicated retraction of $X$ scales the $z$ coordinate to zero. The positive trefoil is read with the sphere orientation of the deleted ball. The induced boundary orientation of the remaining complex surface is opposite. Either forget the boundary orientation as in Theorem~\ref{thm:open-vanishing} or reverse the orientation of $X$.
\end{example}

\begin{example}[Non-coprime cyclic degree $w=3$ on the trefoil]\label{ex:degree-three}
For the trefoil take the one-stage shell in Lemma~\ref{lem:open-book} before slowing the longitudinal speed at the root, omitting the stationary connector. On the complementary solid torus of the unknot rotate the disk coordinate with its boundary longitude. For $(a,b)=(2,3)$ the two speeds on the common torus are $1/3$ and $1/2$, so the flow extends by these rigid rotations. The resulting return $h$ has order six, with boundary turn $1/6$. Adding the connector and interpolating both at the root and at the unknot interface changes the return only by an isotopy allowing boundary rotation. Its mapping torus is therefore the ordinary trefoil exterior, with no fixed marking required. The page is a once-punctured torus, since its first Betti number is the degree of $\Delta_{2,3}=t^2-t+1$ by~\eqref{eq:alex-prod}. The same characteristic polynomial and Cayley--Hamilton give $(h^3)_*=-I$.

Let $V=D^2_z\times S^1_\zeta$ and $\iota(z,\zeta)=(\bar z,\bar\zeta)$. This preserves orientation, negates $H_1(V;\Z)$ and acts by $-I$ on $H_1(\partial V;\Z)$. Let $B$ be a small invariant round disk about $(1,1)$ in angular coordinates on $\partial V$. On the once-punctured torus $\partial V\setminus\operatorname{int}B$ the restricted map is isotopic to $h^3$ with unmarked boundary. Indeed capping and marking the center identifies the mapping class group allowing boundary rotation with that of the once-marked torus. One can straighten the germ at the marked point to a rotation, with the same construction along an isotopy, or use the capping sequence \cite[Proposition~3.19]{FM2012}, since boundary twists become trivial when boundary rotation is allowed. For a torus forgetting the marked point induces an isomorphism on mapping classes, as an isotopy can be translated at each time to fix that point. Now apply \cite[Theorem~2.5]{FM2012}.

Form the mapping torus $X_0$ of $\iota$ on $V$. Since $1-\iota_*=2$ on $H_1(V;\Q)$, the Wang sequence gives $H_j(X_0;\Q)=0$ for $j\ge2$, and $H_1(X_0;\Q)=\Q$ generated by the time section $\gamma$ through $(1,1)$. The mapping torus of $B$ is a tubular neighborhood of $\gamma$, trivialized by sending $(z,t)$ in disk coordinates to $(e^{\pi i t}z,e^{2\pi i t})$. Attach a two-handle there along $\gamma$ using this product and round corners. In the pair with $X_0$ the only relative rational homology is generated by the two-handle in degree two, mapping isomorphically to $H_1(X_0;\Q)$. The resulting $X$ is a rational homology ball. The cocore is a proper smooth disk $D$. Deleting its boundary from $\partial X$ leaves the mapping torus of the punctured boundary torus with a product end appended, hence the interior of the mapping torus of $h^3$. This is the connected cyclic cover of degree three of $S^3\setminus T_{2,3}$. Here the family period is $6$ and the signed count is $1$.
\end{example}

\begin{example}[Nonzero $b_1,b_3$ and arbitrary meridian index $c\ge 1$]\label{ex:even-index}
Let $D_0\subset B^4$ be the disk from Lemma~\ref{lem:ribbon-converse}. Take the \emph{interior} connected sum of $B^4$ with $S^1\times S^3$ away from $D_0$. The result $X_1$ is a punctured $S^1\times S^3$, with boundary $S^3$, $b_1=b_3=1$ and $b_2=0$. In $H_1(X_1\setminus D_0;\Z)$ a generator $t$ from the product summand and an inverse disk meridian $\mu$ freely generate $\Z^2$. This follows from excision of the normal disk bundle in the original ball and Mayer--Vietoris across the sum sphere.

For $c\ge1$ represent $\mu-ct$ by an embedded circle in the interior of the exterior. General position permits this and the oriented normal three-plane bundle over a circle is trivial. Replace its $S^1\times D^3$ neighborhood by $D^2\times S^2$ with a chosen framing, preserving orientation. Removal of a circle in codimension three leaves first homology unchanged by general position, and the replacement kills exactly the indicated class by Mayer--Vietoris. Thus in the new exterior $H_1$ is infinite cyclic on $t$, with $\mu=ct$. In the ambient $X_{(c)}$ the relation is $ct=0$, so $H_1(X_{(c)};\Z)=\Z/c$. Its boundary remains $S^3$ and the disk is unchanged. The Euler characteristic increases by two to $1$. Rational duality and the connected sphere boundary give $b_3=b_1=0$, hence $b_2=0$. This gives the required rational balls separately from $X_1$.
\end{example}

\begin{proof}[Proof of Proposition~\ref{prop:sharpness}]
Assertion~(1) is given by Example~\ref{ex:even-index}, assertion~(2) by Example~\ref{ex:cone}, assertion~(3) by Example~\ref{ex:cusp}, and assertion~(4) by Example~\ref{ex:degree-three}.
\end{proof}

\bibliographystyle{amsplain}
\begingroup\raggedright\bibliography{refs}\endgroup

\end{document}